\documentclass[a4paper, 11pt]{amsart}
\usepackage{amssymb}
\usepackage{amsmath,mathtools}
\usepackage{array,longtable}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=magenta,citecolor=magenta,urlcolor=magenta]{hyperref}
\usepackage[hmargin=1.5cm, vmargin=2.5cm]{geometry}
\usetikzlibrary{arrows,arrows.meta}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{theorem*}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Qut}{Qut}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\G}{\Gamma}
\newcommand{\Lam}{\Lambda}
\newcommand{\id}{\mathrm{id}}

\newcommand{\bbone}{\mathbf 1}
\newcommand{\hG}{\widehat{\Gamma}}
\begin{document}

\title[Solution groups and a Frucht theorem for discrete group duals]{A Frucht theorem for discrete group duals}

\author{J.P. McCarthy}
\address{%
Department of Mathematics\\
Munster Technological University\\
Cork\\
Ireland}

\email{jp.mccarthy@mtu.ie}
\date{12 December 2026}
\begin{abstract}
Extending the work of Roberson and Schmidt and of van Dobben de Bruyn,
Roberson and Schmidt on binary solution groups, it is shown that a discrete
group dual has the Frucht property if and only if it is the dual of a
homogeneous solution group of a linear system over a finite cyclic ring.
The smallest nonabelian finite group whose dual has the Frucht property
is the Mermin--Peres solution group, of order $32$, and the smallest
nontrivial finite perfect example is $\operatorname{PSL}(2,19)$, of order
$3420$. Applying existing results on representation groups of sporadic
geometries and binary solution-group realisation shows that the dual of
the Monster is the full quantum automorphism group of a classically
asymmetric finite graph. Further examples include the duals of the
alternating groups $A_n$ for $n\geq8$ and the extraspecial groups of order
$p^5$ and exponent $p$ for odd primes $p$.

\smallskip\noindent\textbf{Author's verification.}
Substantial parts of this paper have been checked by the author. Artificial
intelligence has also been used extensively in the development, exposition and
checking of the mathematics. It is the author's intention to personally verify
all the mathematics in this paper. This process is ongoing.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}

The symmetries of an object form a group. Is the converse true? For finite groups,
Frucht showed in 1939 that every such group is the automorphism group of a finite
graph \cite{Frucht1939}. For a discrete group $\G$, the question here is whether
there exists a finite simple graph $X$ with $\Qut(X)\cong\widehat\G$ as compact
quantum groups. This is the \emph{Frucht property} for $\widehat\G$.

Banica and the author established obstructions for ordinary graphs by considering
the classical symmetries forced by a quantum action \cite[\S\S5--6]{BanicaMcCarthy2021}.
Roberson and Schmidt realised binary solution-group duals on coloured graphs
\cite[Theorem~3.8]{RobersonSchmidt2022}. Van Dobben de Bruyn, Roberson and
Schmidt obtained ordinary graphs by a decolouring construction and proved
that Frucht's original graphs have no extra quantum symmetry
\cite[Theorem~4.7, Corollary~5.5 and Theorem~8.4]{vdBRS2025}.
Their work is a principal starting point for the present paper. Section~\ref{sec:sufficiency}
extends their graph construction from binary systems to systems over finite
cyclic rings, while Sections~\ref{sec:magic-representations}--\ref{sec:necessity}
establish the converse. Their involution systems for finite perfect groups
\cite[\S6]{vdBRS2025} also supply the starting presentations for the perfect-group
investigation and the alternating-group result below.
For finite quantum graphs, Brannan,
Gromada, Matsuda, Skalski and Wasilewski proved a Frucht theorem for all finite
quantum groups \cite[Theorem~A]{BrannanEtAl2025}. Appendix~\ref{app:frucht-framework}
explains the role of the choice of objects in these statements.

The following characterisation concerns ordinary graphs. The row relations impose
commutation only among the variables occurring together in that row.

\begin{definition}[Homogeneous modular solution group]\label{def:solution}
Fix \(m\ge2\), and let $M=(a_{ki})\in M_{r\times n}(\mathbb{Z}_m)$.  For a row \(k\) put
\[
S_k=\{i: a_{ki}\ne0\}.
\]
The \emph{homogeneous modular solution group} \(\Gamma_m(M)\) is generated by \(g_1,\ldots,g_n\), with defining relations
\begin{align}
 g_i^m&=1 &&(1\le i\le n),\label{eq:orders}\\
 [g_i,g_j]&=1 &&(i,j\in S_k,\;1\le k\le r),\label{eq:localcomm}\\
 \prod_{i\in S_k}g_i^{a_{ki}}&=1 &&(1\le k\le r).\label{eq:rowrel}
\end{align}
The product in \eqref{eq:rowrel} is well defined because of \eqref{eq:localcomm}.  Coefficients are represented by integers, with exponents taken modulo \(m\).
\end{definition}

\begin{theorem}[Characterisation]\label{thm:main}
For a discrete group \(\G\), the following conditions are equivalent.
\begin{enumerate}[label=(\roman*)]
\item There exists a finite, simple, undirected graph \(X\) with \(\Qut(X)\cong\widehat\G\).
\item There are \(m\ge2\) and a finite matrix \(M\) over \(\Z/m\Z\) such that \(\G\cong\Gamma_m(M)\).
\end{enumerate}
The isomorphism in (i) is that of compact quantum groups. The group $\G$ may be infinite.
\end{theorem}

The idea of the forward implication is that adjacency sees precisely which pairs
of coefficients have nonzero product. For a discrete group dual these products
record how the finite abelian orbit subgroups intersect. Amalgamating the orbit
subgroups along these intersections gives back $\G$ and supplies its equations
(Sections~\ref{sec:magic-representations}--\ref{sec:necessity}). Conversely,
a cyclic Frucht graph represents each variable, and incidence with the equation
vertices imposes the row relations (Section~\ref{sec:sufficiency}).

The quotient obstructions in Section~\ref{sec:obstructions} exclude, in
particular, a faithful action of the binary icosahedral dual on an asymmetric
graph, as contemplated in \cite[end of \S6]{BanicaMcCarthy2021}. Together
with the positive constructions, they give the two order minima stated in the
abstract. Appendix~\ref{app:perfect-census}
accounts for all $55$ nontrivial perfect groups through order $7560$.
Section~\ref{sec:further} treats sporadic and alternating groups and an
odd-order extraspecial family.

The computational materials, group presentations, perfect-group census and
research provenance accompanying the paper are collected at
\begin{center}
\url{https://github.com/JPMcCarthy101/frucht-duals}.
\end{center}

\section{Preliminaries}\label{sec:preliminaries}
The notation $C(\mathbb G)$ denotes the universal function algebra of a
compact quantum group; a morphism of function algebras is a unital
$*$-homomorphism intertwining the coproducts (contravariant to the
corresponding quantum group morphism).
For a discrete group $\G$ write $C(\widehat\G)=C^*(\G)$ for its full group
$\mathrm C^*$-algebra. The polynomial Hopf $*$-algebra is
$\mathcal O(\widehat\G)=\mathbb C\G$, with $\Delta(g)=g\otimes g$.
Write $\lambda$ for the left regular representation, whose image gives the reduced completion. On $\mathbb C\G$
the Haar trace $h$ takes the coefficient of the identity, so that
$h(x^*x)=\sum_g|a_g|^2$ for $x=\sum_g a_g g$.

A \emph{magic unitary} is a square matrix of projections whose rows and columns
are partitions of unity. It is a corepresentation if
$\Delta(u_{ij})=\sum_k u_{ik}\otimes u_{kj}$. A magic corepresentation on the
vertices of a finite simple undirected graph $X$ preserves adjacency when
$du=ud$, where $d$ is its adjacency matrix. The universal algebra on these
relations is $C(\Qut(X))$; the notation $G^+(X)=\Qut(X)$ is also used.
An action gives a morphism from this algebra to the acting quantum group's
function algebra. The action is faithful when its coefficients generate that
algebra, and full realisation means the morphism is an isomorphism.
Abelianising the universal algebra gives $C(G(X))$, where $G(X)=\Aut(X)$
(Appendix~\ref{app:quantisation}).

Vertices $i,j$ are in the same orbit when $u_{ij}\ne0$.
Ordered pairs $(i,k)$ and $(j,\ell)$ are in the same \emph{orbital} when
$u_{ij}u_{k\ell}\ne0$. For distinct orbits $V,W$ the mixed orbital is
\emph{total} when all of $V\times W$ is one orbital.
\begin{lemma}[Adjacency and nonzero products {\cite[Theorem~5.5]{BanicaMcCarthy2021}}]\label{lem:orbitals}\label{sec:fourier}
For a magic corepresentation $u$, the relation $du=ud$ is equivalent to
\[
 u_{ij}u_{k\ell}\ne0\quad\Longrightarrow\quad d_{ik}=d_{j\ell}.
\]
\end{lemma}
\begin{proof}
Row and column orthogonality give
\[
 u_{ij}(du-ud)_{i\ell}u_{k\ell}
    =(d_{ik}-d_{j\ell})u_{ij}u_{k\ell}.
\]
This gives the implication from adjacency. Conversely the right-hand side
vanishes for every $j,k$. Summing the left-hand side over $j,k$ gives
$(du-ud)_{i\ell}=0$.
\end{proof}
\section{Magic representations of discrete group duals}\label{sec:magic-representations}

\subsection{Classification of transitive magic representations}

Proposition~2.2 of \cite{BanicaMcCarthy2021} gives transitive magic
representations from cyclic subgroups. The description in Theorem~2.3
there overlooks other finite abelian subgroups. Simon Schmidt pointed out
this issue. In particular a Klein four-group can occur in an orbit of
$\widehat{A_4}$ or $\widehat{A_5}$, so the totality assertion in the proof
of Theorem~6.5 there needs correction. Section~\ref{sec:motivate} gives the
repaired arguments.

Over $\mathbb C$, Bichon's grading of the algebra of functions on each
orbit gives a transitive finite abelian permutation group, hence its
regular action \cite[Lemma~5.1, Proposition~5.2 and Corollary~5.3]{Bichon2008}.
The grading is faithful on the subgroup supporting that block. A singleton
has support $\{e\}$. The following alternative proof gives the individual
coefficients. A \emph{duality map} is an isomorphism
$\theta:H\to\widehat H$ satisfying $\theta(g)(h)=\theta(h)(g)$.
\begin{proposition}
Each transitive magic representation of $C(\widehat{\Gamma})$ is given by $u^H\in M_{|H|}(C(\widehat{\Gamma}))$ for a finite abelian subgroup $H\leq \Gamma$, and, up to permutation equivalence,
$$
u^H_{\alpha,\beta}
=\frac{1}{|H|}\sum_{h\in H}
\overline{\theta(\alpha\beta^{-1})(h)}\,h
\qquad (\alpha,\beta\in H),
$$
where $\theta:H\to\widehat H$ is a duality map.
\end{proposition}

\begin{proof}
Let $v\in M_n(C(\widehat\Gamma))$ be transitive. Its entries belong to $\mathbb C\Gamma$.
Its coefficient Hopf $*$-subalgebra is a group algebra $\mathbb CH$ for
a subgroup $H\le\Gamma$: applying a coefficient functional to one leg
of $\Delta(x)=\sum a_g g\otimes g$, for $x=\sum a_g g$ in the subalgebra,
puts $g$ in the subalgebra whenever $a_g\ne0$. Products and involution supply the
subgroup law. Thus
\begin{equation}
\mathrm{C}^*(v_{ij}\colon 1\leq i,j\leq n)
\cong C(\widehat H).
\label{Lambda}
\end{equation}

\bigskip

Let $\Phi:C(\widehat{\Gamma})^*\to M_n(\mathbb{C})$ be the Birkhoff slice:
$$
\Phi(\varphi)_{ij}=\varphi(v_{ij}).
$$
Consider the algebra $A_\Phi$ generated by the Birkhoff slices of states:

$$
A_\Phi=
\langle \Phi(\varphi):
\varphi\in\mathcal{S}(C(\widehat{\Gamma}))\rangle.
$$
The counit gives $\Phi(\varepsilon)=I_n$. The antipode $S$ of the
discrete group dual is the bounded $*$-antihomomorphism $g\mapsto g^{-1}$.
Thus $\varphi\circ S$ is a state. Since $S(v_{ij})=v_{ji}$,
the slices are closed under taking adjoints:
\begin{align*}
(\Phi(\varphi)^*)_{ij}
&=\overline{\varphi(v_{ji})}\\
&=\varphi(v_{ji}^*)\\
&=\varphi(v_{ji})\\
&=\varphi(S(v_{ij}))\\
&=\Phi(\varphi\circ S)_{ij}\\
\implies\quad
\Phi(\varphi)^*&=\Phi(\varphi\circ S).
\end{align*}
The Birkhoff slice is multiplicative, $\Phi(\varphi\star\psi)=\Phi(\varphi)\Phi(\psi)$, and as $C(\widehat{\Gamma})$ is cocommutative, the convolution of states is commutative, so:
$$
\Phi(\varphi)\Phi(\psi)
=\Phi(\psi)\Phi(\varphi)
\qquad
(\varphi,\psi\in\mathcal{S}(C(\widehat{\Gamma}))).
$$
That is, the algebra $A_\Phi$ generated by the Birkhoff slices of states is a commutative $\mathrm{C}^*$-algebra of $M_n(\mathbb{C})$. Therefore the slices may all be simultaneously diagonalised so that $\dim A_\Phi\leq n$. Furthermore, as the continuous dual $C(\widehat{\Gamma})^*$ is the linear span of the state space, and $\Phi$ is linear, $\Phi(\rho)\in A_\Phi$ for all $\rho\in C(\widehat{\Gamma})^*$.

Since the first row is a partition of unity with each entry nonzero, the $v_{1j}$ are linearly independent. Choose states $\psi_1,\dots,\psi_n\in\mathcal{S}(C(\widehat{\Gamma}))$ with
$$
\psi_k(v_{1j})=\delta_{k,j},
$$
which is possible since the $v_{1j}$ are non-zero mutually orthogonal projections. By considering their first rows, the Birkhoff slices $\Phi(\psi_k)$ for $1\leq k\leq n$ are linearly independent, therefore $\dim A_\Phi=n$.

Suppose $v_{i\ell}$ outside of the first row is not in the linear span of the $v_{1j}$ and choose $\omega\in C(\widehat{\Gamma})^*$ such that $\omega(v_{i\ell})=1$ but equal to zero on each $v_{1j}$. It follows that $\Phi(\omega)\in A_\Phi$ is linearly independent of the $\Phi(\psi_k)$, which is a contradiction to $\dim A_\Phi=n$. Therefore the linear span
$$
\operatorname{span}\{v_{ij}\colon 1\leq i,j\leq n\}
=
\operatorname{span}\{v_{1j}\colon 1\leq j\leq n\}.
$$
The first-row projections span a commutative $*$-algebra of dimension $n$.
It contains every $v_{ij}$ and is already closed. Thus the group algebra
in \eqref{Lambda} is commutative of dimension $n$, so $H$ is abelian of
order $n$.

\bigskip

Choose a Fourier transform implementing Pontryagin duality $\mathcal F:C(\widehat H)\to C(H)$ given by a \emph{duality map}, a group isomorphism $\theta:H\to\widehat H$ which satisfies $\theta(g)(h)=\theta(h)(g)$ (on a product of cyclic groups take the product of the usual symmetric pairings):
$$
\mathcal F(g)(h)=\theta(g)(h).
$$
Since $\theta$ is an isomorphism onto the character group of $H$, this defines a unital $*$-isomorphism. This unital $*$-isomorphism is an isomorphism of compact quantum groups:
\begin{align*}
\Delta_{C(H)}(\mathcal F(g))(h,k)
&=\mathcal F(g)(hk)&\\
&=\theta(g)(hk)&\\
&=\theta(g)(h)\theta(g)(k)&
\qquad
(\theta(g)\in\operatorname{Hom}(H,\mathbb T))\\
&=\mathcal F(g)(h)\mathcal F(g)(k)&\\
&=(\mathcal F(g)\otimes\mathcal F(g))(h,k)&
\qquad
(C(H\times H)\cong C(H)\otimes C(H))\\
&=((\mathcal F\otimes\mathcal F)(g\otimes g))(h,k)&\\
&=((\mathcal F\otimes\mathcal F)
\Delta_{C(\widehat H)}(g))(h,k),&\\
\implies\quad
\Delta_{C(H)}\circ\mathcal F
&=(\mathcal F\otimes\mathcal F)
\circ\Delta_{C(\widehat H)}&.
\end{align*}

Therefore, $\mathcal F(v)$ is a transitive magic representation of $H$, necessarily, due to transitivity and $|H|=n$, with entries $\mathcal F(v_{ij})$ minimal projections in $C(H)$, that is each is of the form $\delta_h\in C(H)$. The (classical) transitive magic representation $\mathcal F(v)$ defines a transitive action $H\curvearrowright\{1,2,\dots,n\}$:
$$
h\cdot j=i
\iff \mathcal F(v_{ij})(h)=1.
$$
As $|H|=n$, this transitive action is regular, which implies that the indices may be given by $\alpha,\beta\in H$:
$$
\mathcal F(v_{\alpha,\beta})
=\delta_{\alpha\beta^{-1}}.
$$

\bigskip

Finally, applying the inverse Fourier transform over $H$ gives the precise form of the $v_{\alpha,\beta}$, and equivalence up to permutations of $H$. Indeed, by character orthogonality and the symmetry of $\theta$,
$$
\mathcal F^{-1}(\delta_g)
=
\frac{1}{|H|}
\sum_{h\in H}
\overline{\theta(g)(h)}\,h
\qquad(g\in H).
$$
Therefore,
$$
v_{\alpha,\beta}
=
\frac{1}{|H|}
\sum_{h\in H}
\overline{\theta(\alpha\beta^{-1})(h)}\,h
\qquad(\alpha,\beta\in H).
$$
\end{proof}

As either index varies over $H$, with the other fixed,
$\theta(\alpha\beta^{-1})$ ranges over all of $\widehat H$.
Thus every row and column consists of the complete family
of Fourier projections
\begin{equation}p_{H,\chi}=\frac{1}{|H|}
\sum_{h\in H}
\overline{\chi(h)}\,h\qquad (\chi\in\widehat{H}),\label{eq:fourierproj}\end{equation}
each appearing exactly once. In particular, the choice of
duality map changes only the labelling of the coefficients,
not which Fourier projections occur.

\subsection{The mixed-block product test}
\begin{lemma}[Exact mixed-block product test]\label{lem:intersection}
Let \(H,K\le\G\) be finite abelian subgroups and \(\chi\in\widehat H\), \(\psi\in\widehat K\).  Then
\begin{equation}\label{eq:intersection}
 p_{H,\chi}p_{K,\psi}\ne0
 \quad\Longleftrightarrow\quad
 \chi|_{H\cap K}=\psi|_{H\cap K}.
\end{equation}

\end{lemma}
\begin{proof}
Put \(I=H\cap K\). When restricted to the algebra of regular functions $\mathcal{O}(\widehat{\Gamma})\cong \mathbb{C}\Gamma$, the Haar state on $C(\widehat{\Gamma})$ is given by the coefficient of the identity.  Expanding \eqref{eq:fourierproj}, and using orthogonality of characters, gives
\begin{align*}
h(p_{H,\chi}p_{K,\psi})
 &=\frac{1}{|H||K|}\sum_{g\in I}\overline{\chi(g)}\psi(g)\\
 &=\begin{cases}\displaystyle\frac{|I|}{|H||K|},&\chi|_I=\psi|_I,\\[4pt]
 0,&\text{otherwise}.
 \end{cases}
\end{align*}
  The group-ring trace formula in Section~\ref{sec:preliminaries} gives faithfulness on $\mathbb C\Gamma$. As $h$ is tracial, for projections $p,q\in C(\widehat{\Gamma})$, $h(pq)=h(|pq|^2)$. Therefore if $h(pq)=0$ for projections $p,q\in\mathcal{O}(\widehat{\Gamma})$, then $pq=0$ in $\mathcal{O}(\widehat{\Gamma})$, hence also in its universal completion.
\end{proof}

In particular, two Fourier coefficients in blocks \(H_i,H_j\) have zero product precisely when the corresponding characters restrict differently to \(H_i\cap H_j\).

\section{From a Frucht dual to a solution group}\label{sec:necessity}
\subsection{Universal abelian amalgamation}\label{sec:amalgam}
For each orbit take its finite abelian support subgroup inside $\Gamma$.\footnote{The development of this construction is described in \hyperref[sec:origins]{Origins, AI assistance and verification}.}
Use each distinct subgroup $H_i$ once in the free product below. Two
isomorphic subgroups with different elements remain separate factors.
If $H_i$ supports several orbits, all those blocks are retained in the
fundamental matrix. Write $\jmath_i$ for the free-product inclusion and
$\iota_i$ for its composite with the quotient onto $\Lambda$.

\begin{proposition}[Universal amalgam rigidity]\label{prop:rigidity}
Suppose \(X\) is a finite graph and \(G^+(X)\cong\widehat\G\).

Let \(H_1,\ldots,H_s\le\G\) be the finite abelian subgroups occurring in the transitive Fourier-block decomposition of the fundamental magic representation.  Form the group
\begin{equation}\label{eq:lambda}
 \Lam=\bigl(H_1*\cdots*H_s\bigr)\Big/
 \left\langle\!\left\langle
\jmath_i(h)\jmath_j(h)^{-1}:h\in H_i\cap H_j
 \right\rangle\!\right\rangle,
\end{equation}
where the relations identify the two copies of each common element.
Then the canonical surjection $\pi:\Lambda\twoheadrightarrow\Gamma$ is an isomorphism.
\end{proposition}
\begin{proof}

Choose a compact-quantum-group isomorphism
$\varphi:C(G^+(X))\to C^*(\G)$ and transport its
fundamental magic unitary to
$u\in M_{|X|}(C^*(\G))$. Up to indexing, its
transitive blocks are of the form $u^{H_i}$,
for abelian subgroups $H_i\leq\Gamma$.
The coefficients of $u$ belong to the group algebras $\mathbb C H_i$
and generate $C^*(\Gamma)$. Put $K=\langle H_1,\ldots,H_s\rangle$.
If $g\notin K$, the bounded functional
$x\mapsto\langle\delta_g,\lambda(x)\delta_e\rangle$ for the left regular
representation $\lambda$ (inner product linear in its second variable)
vanishes on the closed algebra generated by $K$, whereas its value on
$g$ is one. Hence $K=\Gamma$.
Furthermore, the inclusions $H_i\hookrightarrow\Gamma$
agree on their intersections $H_i\cap H_j$,
so the elements of the $H_i$ satisfy the
defining amalgamation relations of $\Lambda$.
Therefore, by the universal property, there is
a homomorphism $\pi:\Lambda\to\Gamma$ satisfying
$\pi\circ\iota_i(h)=h$ for every $h\in H_i$.
Since the $H_i$ generate $\Gamma$, this
homomorphism is surjective.

The homomorphism $\pi:\Lambda\to\Gamma$ preserves the
intersections of the subgroups $H_i$.

First, since $\pi\circ\iota_i:H_i\to\Gamma$
is the inclusion map, each $\iota_i$ is injective.
Thus each $\iota_i$ identifies $H_i$ with an
isomorphic copy $\iota_i(H_i)$ inside $\Lambda$.

For $h\in H_i\cap H_j$, the defining relations
of $\Lambda$ give
\[
\iota_i(h)=\iota_j(h).
\]
Consequently,
\[
\iota_i(H_i\cap H_j)
\subseteq \iota_i(H_i)\cap\iota_j(H_j).
\]

Conversely, suppose
$x\in\iota_i(H_i)\cap\iota_j(H_j)$.
Then there exist $h\in H_i$ and $k\in H_j$
such that
\[
x=\iota_i(h)=\iota_j(k).
\]
Applying $\pi$ gives
\[
h=\pi(\iota_i(h))
 =\pi(\iota_j(k))=k.
\]
Hence $h=k\in H_i\cap H_j$, and therefore
$x\in\iota_i(H_i\cap H_j)$.

It follows that
\[
\iota_i(H_i)\cap\iota_j(H_j)
=\iota_i(H_i\cap H_j)
=\iota_j(H_i\cap H_j).
\]
In particular, the restriction of $\pi$ gives
an isomorphism
\begin{equation}\label{eq:intersections-preserved}
\left.\pi\right|_{\iota_i(H_i)\cap\iota_j(H_j)}
:
\iota_i(H_i)\cap\iota_j(H_j)
\xrightarrow{\ \cong\ }
H_i\cap H_j.
\end{equation}

Construct
$\widetilde u\in M_{|X|}(C^*(\Lam))$
by using, in each transitive block, the same
Fourier projection formulas applied to the
isomorphic copies $\iota_i(H_i)$ in $\Lam$,
with the same indexing as in $u$.
The diagonal blocks are magic, and all
off-block entries are zero, so $\widetilde u$
is magic.

Consider two nonzero coefficients of $u$,
say $p_{H_i,\chi}$ and $p_{H_j,\psi}$,
where $\chi\in\widehat{H_i}$ and
$\psi\in\widehat{H_j}$.
The corresponding coefficients of
$\widetilde u$ are
$p_{\iota_i(H_i),\widetilde\chi}$ and
$p_{\iota_j(H_j),\widetilde\psi}$,
where the characters are transported
through the isomorphisms $\iota_i$ and
$\iota_j$, respectively. Thus
\[
\widetilde\chi(\iota_i(h))=\chi(h),
\qquad
\widetilde\psi(\iota_j(k))=\psi(k).
\]

By \eqref{eq:intersections-preserved},
the restriction of $\pi$ is an isomorphism
from
$\iota_i(H_i)\cap\iota_j(H_j)$
onto $H_i\cap H_j$.
Consequently, the restrictions of
$\chi$ and $\psi$ agree on $H_i\cap H_j$
if and only if the restrictions of
$\widetilde\chi$ and $\widetilde\psi$
agree on
$\iota_i(H_i)\cap\iota_j(H_j)$.

Applying Lemma~\ref{lem:intersection}
in the two ambient groups therefore gives
\[
p_{H_i,\chi}p_{H_j,\psi}=0
\quad\Longleftrightarrow\quad
p_{\iota_i(H_i),\widetilde\chi}
p_{\iota_j(H_j),\widetilde\psi}=0.
\]
Thus any two corresponding coefficients
of $u$ and $\widetilde u$ have zero product
simultaneously. Products involving
off-block entries, which are identically
zero in both matrices, cause no difficulty.

Since $ud=du$, Lemma~\ref{lem:orbitals}
now implies
\[
\widetilde u d=d\widetilde u.
\]

Universality therefore gives a unital \(*\)-homomorphism
\[
 q:C(G^+(X))\longrightarrow C^*(\Lam),
\]
whose image contains the Fourier projections of all the factors.  By Fourier inversion those projections recover every generator of \(\Lam\), proving surjectivity.  The induced quotient \(C^*(\pi):C^*(\Lam)\twoheadrightarrow C^*(\G)\) satisfies
\[
 C^*(\pi)\circ q=\varphi.
\]
As \(\varphi\) is an isomorphism, \(q\) has zero kernel.  Hence \(q\) and \(C^*(\pi)\) are both isomorphisms.
Since $C^*(\pi)$ is injective and the canonical map
$\Lambda\to C^*(\Lambda)$ is injective, it follows
that $\pi$ is injective.

\end{proof}

\subsection{From the amalgam to a modular linear system}\label{sec:tables}

Recall that the exponent of a finite group $G$ is the least
integer $m>0$ such that $g^m=e$ for all $g\in G$.

\begin{proposition}[Multiplication-table system]\label{prop:tables}
Let $\Gamma$ be a group generated by finite abelian subgroups
$H_1,\ldots,H_s$, and suppose that $\Gamma$ is their universal
amalgam along their pairwise intersections, as in
\eqref{eq:lambda}. Then $\Gamma$ is a homogeneous solution
group over $\Z_m$ for any integer $m\geq 2$ divisible by
$\exp(H_1\times\cdots\times H_s)$.
\end{proposition}

\begin{proof}
Write $S=H_1\cup\cdots\cup H_s$. By assumption, the elements
of $S$ generate $\Gamma$.

Introduce a variable $x_g$ for each $g\in S\setminus\{e\}$,
and write $x_e=0$ as a convention, not as a variable.
For every $i=1,\ldots,s$ and every ordered pair
$g,h\in H_i$, introduce the equation
\begin{equation}\label{eq:table-equations}
x_g+x_h-x_{gh}=0\pmod m.
\end{equation}
The ordered pairs $(g,e)$ and $(e,g)$ may be omitted,
as their equations reduce to $0=0$.
If variables coincide, collect their coefficients modulo $m$.
For example, for the ordered pair $(g,g)$, the equation
\[
x_g+x_g-x_{g^2}=0
\]
becomes
\[
2x_g-x_{g^2}=0,
\]
with coefficients interpreted modulo $m$.
The resulting equations form a finite homogeneous linear
system $Mx=0$ over $\Z_m$.

Let $L=\Gamma_m(M)$ be its homogeneous solution group,
with canonical generators $X_g$ for
$g\in S\setminus\{e\}$, and write $X_e=e$.

For each $i$ the rows give
\begin{equation}\label{eq:tableproduct}
 X_gX_h=X_{gh}\qquad(g,h\in H_i).
\end{equation}
For distinct nonidentity $g,h$ with $gh\ne e$, the three letters are
distinct and the row imposes commutation and the product relation.
If $gh=e$, the row gives $X_h=X_g^{-1}$. A repeated letter gives
$X_{g^2}=X_g^2$, with $X_e=1$. At $m=2$, $g^2=e$ in $H_i$ and the
order relation already supplies $X_g^2=1$. An identity letter gives
the stated equality by convention.
Consequently, for each $i$, the assignment
\[
\phi_i:H_i\to L,\qquad g\mapsto X_g
\]
is a group homomorphism. Moreover, if
$g\in H_i\cap H_j$, then
\[
\phi_i(g)=X_g=\phi_j(g),
\]
since there is only one variable for each
element of $S$. Thus the homomorphisms $\phi_i$
respect the defining identifications of the universal
amalgam. By its universal property, they induce a
homomorphism
\[
f:\Gamma\to L.
\]

Conversely, the elements $g\in S$ satisfy the defining relations of $L$ in $\Gamma$.

First, each $g\in S$ belongs to $H_i$ for some
$i$. Since $\exp(H_i)\mid m$, it follows that
$g^m=e$. Thus the order-$m$ relations are satisfied.

Second, the commutation relations of $L$ require
that generators corresponding to variables occurring
with nonzero coefficients in the same equation commute.
Every equation \eqref{eq:table-equations} arises from
elements $g,h,gh$ of a single subgroup $H_i$.
Since $H_i$ is abelian, these elements commute in
$\Gamma$. Thus all the required commutation relations
are satisfied.

Finally, the equation relation associated with
\eqref{eq:table-equations} is
\[
X_gX_hX_{gh}^{-1}=e,
\]
which holds under the assignment $X_g\mapsto g$,
since $gh(gh)^{-1}=e$ in $H_i$, and hence in
$\Gamma$. Collecting repeated variables and reducing
coefficients modulo $m$ does not affect this conclusion,
because the relevant elements commute and have
$m$-th power equal to $e$.

Therefore, by the universal property of the presentation
of $L$, the assignment $X_g\mapsto g$ extends to a
homomorphism
\[
h:L\to\Gamma.
\]

For every $g\in S$,
\[
(h\circ f)(g)=h(X_g)=g.
\]
Since $S$ generates $\Gamma$, this gives
$h\circ f=\mathrm{id}_\Gamma$.
Similarly, for every canonical generator $X_g$ of $L$,
\[
(f\circ h)(X_g)=f(g)=X_g.
\]
Since the $X_g$ generate $L$, this gives
$f\circ h=\mathrm{id}_L$.

Hence $f$ and $h$ are inverse isomorphisms, and
\[
\Gamma\cong\Gamma_m(M).
\]
\end{proof}

\begin{corollary}[Graph to modular system]\label{cor:necessary}
If \(G^+(X)\cong\widehat\G\) for a finite graph \(X\), then \(\G\cong\Gamma_m(M)\) for some finite homogeneous modular system.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:rigidity}, then Proposition~\ref{prop:tables}.
\end{proof}

\section{From a solution group to a Frucht dual}\label{sec:sufficiency}
\subsection{Cyclic Frucht graphs and the coloured graph}\label{sec:gadget}
Let $M$ be a homogeneous system over $\mathbb Z_m$, $m\ge2$.
The aim is to construct a finite graph $X_M$ with
$G^+(X_M)\cong\widehat{\Gamma_m(M)}$. In the binary graph of
\cite[Definition~3.8]{vdBRS2025}, following \cite{RobersonSchmidt2022},
incidence records agreement between a value of a variable and a
satisfying assignment to an equation. Over $\mathbb Z_m$ each variable
is represented by a cyclic Frucht graph, with a distinguished orbit
carrying all $m$ translations.
\begin{lemma}[A cyclic graph with a distinguished regular orbit]\label{lem:frucht}
For every $m\ge2$ there exists a finite graph $F_m$ such that
$$
G^+(F_m)\cong \Z_m,
$$
and $F_m$ contains a $\Z_m$-invariant orbit
$$
P=\{p_t:t\in \Z_m\}
$$
on which $\Z_m$ acts regularly by
$$
a\cdot p_t=p_{a+t}.
$$
\end{lemma}

\begin{proof}
For $m\geq3$, take Frucht's original graph associated to $\Z_m$
\cite[Definition~8.1]{vdBRS2025}. The original Cayley vertices have
degree $2(m-1)$ and the auxiliary vertices have degree at most three.
Translation sends each branch for $(t,t+d)$ to the branch in the same
position for $(t+a,t+a+d)$. The original vertices therefore form a
regular orbit. Frucht's construction gives the classical automorphism
group $\mathbb Z_m$, and \cite[Theorem~8.4]{vdBRS2025} identifies this
with the full quantum automorphism group. For $m=2$ take $F_2=K_2$
with the usual action on its two vertices.
\end{proof}
\begin{example}
The edge-coloured directed Cayley graph of $\mathbb Z_3$ and its corresponding Frucht graph $F_3$. The decolouring asymmetric subgraphs respect the rotation action on the distinguished regular orbit $P=\{p_0,p_1,p_2\}$.

\begin{center}
\begin{tikzpicture}[
  line cap=round,line join=round,
  edge/.style={line width=.58pt},
  aux/.style={circle,fill=black,inner sep=0pt,minimum size=2.65pt},
  main/.style={circle,draw=black,fill=white,line width=.8pt,inner sep=0pt,minimum size=5.8pt},
  plus/.style={-{Stealth[length=2.4mm,width=1.65mm]},line width=.85pt},
  minus/.style={-{Stealth[length=2.4mm,width=1.65mm]},line width=.7pt,dash pattern=on 2.8pt off 2pt},
  lab/.style={font=\small,inner sep=1pt}]
  \node[main] (c0) at (0.0000,1.2912) {};
  \node[main] (c1) at (1.1182,-0.6456) {};
  \node[main] (c2) at (-1.1182,-0.6456) {};
  \draw[plus] (c0) to[bend left=12] (c1);
  \draw[minus] (c1) to[bend left=12] (c0);
  \draw[plus] (c1) to[bend left=12] (c2);
  \draw[minus] (c2) to[bend left=12] (c1);
  \draw[plus] (c2) to[bend left=12] (c0);
  \draw[minus] (c0) to[bend left=12] (c2);
  \node[lab,anchor=south] at (c0.north) {$p_0$};
  \node[lab,anchor=north west] at (c1.south east) {$p_1$};
  \node[lab,anchor=north east] at (c2.south west) {$p_2$};
  \node[font=\small] at (0,2.95) {$\operatorname{Cay}(\mathbb{Z}_3,\{1,2\})$};
  \draw[plus] (-1.02,-1.58) -- (-.45,-1.58) node[right,font=\small] {$+1$};
  \draw[minus] (.30,-1.58) -- (.87,-1.58) node[right,font=\small] {$-1$};
  \node[font=\Large] at (1.98,0) {$\longrightarrow$};
  \begin{scope}[xshift=4.9cm]
    \coordinate (p0) at (0.0000,2.0496);
    \coordinate (p1) at (1.7750,-1.0248);
    \coordinate (p2) at (-1.7750,-1.0248);
    \coordinate (q011) at (0.9571,1.2084);
    \coordinate (q012) at (1.1723,1.3327);
    \coordinate (q013) at (1.3875,1.4569);
    \coordinate (q014) at (1.6027,1.5812);
    \coordinate (r011) at (1.5251,0.2246);
    \coordinate (r012) at (1.7403,0.3489);
    \coordinate (r013) at (1.9555,0.4731);
    \coordinate (r014) at (2.1707,0.5974);
    \coordinate (r015) at (2.3859,0.7216);
    \coordinate (q101) at (0.83854,-0.01239);
    \coordinate (q102) at (0.63069,-0.13239);
    \coordinate (r101) at (0.40854,0.73239);
    \coordinate (r102) at (0.20069,0.61239);
    \coordinate (r103) at (-0.00715,0.49239);
    \coordinate (q121) at (0.5680,-1.4330);
    \coordinate (q122) at (0.5680,-1.6815);
    \coordinate (q123) at (0.5680,-1.9300);
    \coordinate (q124) at (0.5680,-2.1785);
    \coordinate (r121) at (-0.5680,-1.4330);
    \coordinate (r122) at (-0.5680,-1.6815);
    \coordinate (r123) at (-0.5680,-1.9300);
    \coordinate (r124) at (-0.5680,-2.1785);
    \coordinate (r125) at (-0.5680,-2.4270);
    \coordinate (q211) at (-0.43000,-0.72000);
    \coordinate (q212) at (-0.43000,-0.48000);
    \coordinate (r211) at (0.43000,-0.72000);
    \coordinate (r212) at (0.43000,-0.48000);
    \coordinate (r213) at (0.43000,-0.24000);
    \coordinate (q201) at (-1.5251,0.2246);
    \coordinate (q202) at (-1.7403,0.3489);
    \coordinate (q203) at (-1.9555,0.4731);
    \coordinate (q204) at (-2.1707,0.5974);
    \coordinate (r201) at (-0.9571,1.2084);
    \coordinate (r202) at (-1.1723,1.3327);
    \coordinate (r203) at (-1.3875,1.4569);
    \coordinate (r204) at (-1.6027,1.5812);
    \coordinate (r205) at (-1.8179,1.7054);
    \coordinate (q021) at (-0.40854,0.73239);
    \coordinate (q022) at (-0.20069,0.61239);
    \coordinate (r021) at (-0.83854,-0.01239);
    \coordinate (r022) at (-0.63069,-0.13239);
    \coordinate (r023) at (-0.42285,-0.25239);
    \draw[edge] (p0) -- (q011);
    \draw[edge] (q011) -- (q012);
    \draw[edge] (q012) -- (q013);
    \draw[edge] (q013) -- (q014);
    \draw[edge] (p1) -- (r011);
    \draw[edge] (r011) -- (r012);
    \draw[edge] (r012) -- (r013);
    \draw[edge] (r013) -- (r014);
    \draw[edge] (r014) -- (r015);
    \draw[edge] (q011) -- (r011);
    \draw[edge] (p1) -- (q101);
    \draw[edge] (q101) -- (q102);
    \draw[edge] (p0) -- (r101);
    \draw[edge] (r101) -- (r102);
    \draw[edge] (r102) -- (r103);
    \draw[edge] (q101) -- (r101);
    \draw[edge] (p1) -- (q121);
    \draw[edge] (q121) -- (q122);
    \draw[edge] (q122) -- (q123);
    \draw[edge] (q123) -- (q124);
    \draw[edge] (p2) -- (r121);
    \draw[edge] (r121) -- (r122);
    \draw[edge] (r122) -- (r123);
    \draw[edge] (r123) -- (r124);
    \draw[edge] (r124) -- (r125);
    \draw[edge] (q121) -- (r121);
    \draw[edge] (p2) -- (q211);
    \draw[edge] (q211) -- (q212);
    \draw[edge] (p1) -- (r211);
    \draw[edge] (r211) -- (r212);
    \draw[edge] (r212) -- (r213);
    \draw[edge] (q211) -- (r211);
    \draw[edge] (p2) -- (q201);
    \draw[edge] (q201) -- (q202);
    \draw[edge] (q202) -- (q203);
    \draw[edge] (q203) -- (q204);
    \draw[edge] (p0) -- (r201);
    \draw[edge] (r201) -- (r202);
    \draw[edge] (r202) -- (r203);
    \draw[edge] (r203) -- (r204);
    \draw[edge] (r204) -- (r205);
    \draw[edge] (q201) -- (r201);
    \draw[edge] (p0) -- (q021);
    \draw[edge] (q021) -- (q022);
    \draw[edge] (p2) -- (r021);
    \draw[edge] (r021) -- (r022);
    \draw[edge] (r022) -- (r023);
    \draw[edge] (q021) -- (r021);
    \node[main] at (p0) {};
    \node[main] at (p1) {};
    \node[main] at (p2) {};
    \node[aux] at (q011) {};
    \node[aux] at (q012) {};
    \node[aux] at (q013) {};
    \node[aux] at (q014) {};
    \node[aux] at (r011) {};
    \node[aux] at (r012) {};
    \node[aux] at (r013) {};
    \node[aux] at (r014) {};
    \node[aux] at (r015) {};
    \node[aux] at (q101) {};
    \node[aux] at (q102) {};
    \node[aux] at (r101) {};
    \node[aux] at (r102) {};
    \node[aux] at (r103) {};
    \node[aux] at (q121) {};
    \node[aux] at (q122) {};
    \node[aux] at (q123) {};
    \node[aux] at (q124) {};
    \node[aux] at (r121) {};
    \node[aux] at (r122) {};
    \node[aux] at (r123) {};
    \node[aux] at (r124) {};
    \node[aux] at (r125) {};
    \node[aux] at (q211) {};
    \node[aux] at (q212) {};
    \node[aux] at (r211) {};
    \node[aux] at (r212) {};
    \node[aux] at (r213) {};
    \node[aux] at (q201) {};
    \node[aux] at (q202) {};
    \node[aux] at (q203) {};
    \node[aux] at (q204) {};
    \node[aux] at (r201) {};
    \node[aux] at (r202) {};
    \node[aux] at (r203) {};
    \node[aux] at (r204) {};
    \node[aux] at (r205) {};
    \node[aux] at (q021) {};
    \node[aux] at (q022) {};
    \node[aux] at (r021) {};
    \node[aux] at (r022) {};
    \node[aux] at (r023) {};
    \node[lab,anchor=south] at ([shift={(0,0.12)}]p0) {$p_0$};
    \node[lab,anchor=north west] at ([shift={(0.12,-0.10)}]p1) {$p_1$};
    \node[lab,anchor=north east] at ([shift={(-0.12,-0.10)}]p2) {$p_2$};
    \node[font=\small] at (0,2.95) {$F_3$};
  \end{scope}
\end{tikzpicture}
\end{center}
\end{example}

The linear system is composed of $r$ modular equations:
$$\sum_{i\in S_k}M_{ki}\alpha_i=0\qquad (1\leq k\leq r).$$
 Their solution sets, $L_k$ are abelian groups:

\begin{proposition}\label{prop:row-solutions}
Let $M\in M_{r\times n}(\Z_m)$,
let $S_k$ denote the support of row $k$, and let
$\Z_m^{S_k}$ denote the set of functions
$S_k\to\Z_m$. Define the solution set of row $k$:
$$
L_k=\left\{\alpha\in\Z_m^{S_k}:
\sum_{i\in S_k}M_{ki}\alpha_i=0\right\}.
$$
Then $L_k$ is a subgroup of the additive group
$\Z_m^{S_k}$.
\end{proposition}

\begin{proof}
Consider the map
$$
f_k:\Z_m^{S_k}\to\Z_m,\qquad
f_k(\alpha)=\sum_{i\in S_k}M_{ki}\alpha_i.
$$
For all $\alpha,\beta\in\Z_m^{S_k}$,
$$
f_k(\alpha+\beta)=f_k(\alpha)+f_k(\beta).
$$
Thus $f_k$ is a homomorphism of additive groups.
Since $L_k=\ker f_k$, it follows that
$L_k$ is an additive subgroup of
$\Z_m^{S_k}$.
\end{proof}

The construction below associates to each solution $\alpha\in L_k$ of the $k$th equation a solution vertex $q_{k,\alpha}$. The induced subgraph on these solution vertices is edgeless. For each variable $x_i$, there is a Frucht graph $F_m^{(i)}$ with $m$ distinguished vertices $p_{i,t}$ representing variable assignments $x_i=t$, together with the decolouring asymmetric subgraphs. Apart from the internal edges of the Frucht graphs, each solution vertex $q_{k,\alpha}$ is connected to the $|S_k|$ distinguished variable vertices representing the assignments given by the solution $\alpha$.

\begin{definition}[Coloured linear system graph $Y_M$]\label{def:graph}
For each variable $i$, take a copy $F_m^{(i)}$ of
the graph $F_m$, with regular orbit
$$
\{p_{i,t}:t\in\Z_m\}.
$$
Colour all vertices of this copy with a unique colour $c_i$. For each equation $k$, take a new set
$$
Q_k=\{q_{k,\alpha}:\alpha\in L_k\},
$$
with its own colour $c'_k$, different from every other colour. Include the edges
\begin{equation}\label{eq:edges}
q_{k,\alpha}\sim p_{i,t}
\quad\Longleftrightarrow\quad
i\in S_k\text{ and }t=\alpha_i.
\end{equation}

\end{definition}

\begin{example}[Three variables over $\Z_3$]\label{ex:z3-threevars}
Consider the homogeneous system
$$
M=\begin{pmatrix}1&1&1\end{pmatrix}
\in M_{1\times 3}(\Z_3),
\qquad x_1+x_2+x_3=0.
$$
The support of the unique row is $S_1=\{1,2,3\}$,
and its solution subgroup is
$$
L_1=\{(a,b,c)\in\Z_3^3:a+b+c=0\}.
$$
Explicitly,
$$
\begin{aligned}
L_1=\{(0,0,0),(0,1,2),(0,2,1),(1,0,2),(1,1,1),(1,2,0),(2,0,1),(2,1,0),(2,2,2)\}.
\end{aligned}
$$

The coloured linear system graph $Y_M$ contains three Frucht graphs
$F_3^{(1)},F_3^{(2)},F_3^{(3)}$, one for each variable.
Their distinguished regular orbits are
$$
P_i=\{p_{i,0},p_{i,1},p_{i,2}\},
\qquad i=1,2,3.
$$
There are also nine solution vertices
$$
Q_1=\{q_{1,\alpha}:\alpha\in L_1\}.
$$
Each solution vertex $q_{1,(a,b,c)}$ is adjacent
to precisely the vertices given by the variable assignments $x_1=a$, $x_2=b$, $x_3=c$:
$$
p_{1,a},\qquad p_{2,b},\qquad p_{3,c}.
$$
For example,
$$
q_{1,(0,1,2)}
\sim p_{1,0},\ p_{2,1},\ p_{3,2}.
$$
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=0.78cm,y=0.78cm,
  orbit/.style={circle,draw=black,fill=black,text=white,
    minimum size=24pt,inner sep=0pt,font=\scriptsize},
  eqv/.style={rectangle,draw=black,fill=white,line width=0.65pt,
    minimum width=24pt,minimum height=17pt,inner sep=1pt,
    font=\scriptsize},
  incidence/.style={black!65,line width=0.45pt,line cap=round},
  groupbox/.style={draw=black!65,dashed,rounded corners=4pt,
    dash pattern=on 3pt off 2.5pt}
]

\foreach \a/\yy in {0/3.15,1/0,2/-3.15}{
  \coordinate (p1\a) at (-7.7,\yy);
  \coordinate (p3\a) at ( 7.7,\yy);
}
\foreach \b/\xx in {0/-3.1,1/0,2/3.1}{
  \coordinate (p2\b) at (\xx,7.7);
}

\coordinate (q000) at (-1.7381,5.2474);
\coordinate (q012) at (-0.9627,3.9307);
\coordinate (q021) at (3.9603,3.0207);
\coordinate (q102) at (-2.0143,1.1246);
\coordinate (q111) at (-0.2255,-0.6487);
\coordinate (q120) at (1.9125,0.3530);
\coordinate (q201) at (-3.0392,-2.0827);
\coordinate (q210) at (0.8740,-3.4165);
\coordinate (q222) at (3.1206,-2.5911);

\draw[groupbox] (-8.65,-4.08) rectangle (-6.65,4.08);
\draw[groupbox] (-4.05,6.78) rectangle (4.05,8.58);
\draw[groupbox] ( 6.65,-4.08) rectangle (8.65,4.08);
\node at (-7.7,4.55) {$F_3^{(1)}$};
\node at (0,9.03) {$F_3^{(2)}$};
\node at (7.7,4.55) {$F_3^{(3)}$};

\draw[incidence] (p10) -- (q000);
\draw[incidence] (p20) -- (q000);
\draw[incidence] (p30) -- (q000);
\draw[incidence] (p10) -- (q012);
\draw[incidence] (p21) -- (q012);
\draw[incidence] (p32) -- (q012);
\draw[incidence] (p10) -- (q021);
\draw[incidence] (p22) -- (q021);
\draw[incidence] (p31) -- (q021);
\draw[incidence] (p11) -- (q102);
\draw[incidence] (p20) -- (q102);
\draw[incidence] (p32) -- (q102);
\draw[incidence] (p11) -- (q111);
\draw[incidence] (p21) -- (q111);
\draw[incidence] (p31) -- (q111);
\draw[incidence] (p11) -- (q120);
\draw[incidence] (p22) -- (q120);
\draw[incidence] (p30) -- (q120);
\draw[incidence] (p12) -- (q201);
\draw[incidence] (p20) -- (q201);
\draw[incidence] (p31) -- (q201);
\draw[incidence] (p12) -- (q210);
\draw[incidence] (p21) -- (q210);
\draw[incidence] (p30) -- (q210);
\draw[incidence] (p12) -- (q222);
\draw[incidence] (p22) -- (q222);
\draw[incidence] (p32) -- (q222);

\node[eqv] at (q000) {$q_{000}$};
\node[eqv] at (q012) {$q_{012}$};
\node[eqv] at (q021) {$q_{021}$};
\node[eqv] at (q102) {$q_{102}$};
\node[eqv] at (q111) {$q_{111}$};
\node[eqv] at (q120) {$q_{120}$};
\node[eqv] at (q201) {$q_{201}$};
\node[eqv] at (q210) {$q_{210}$};
\node[eqv] at (q222) {$q_{222}$};

\foreach \a/\yy in {0/3.15,1/0,2/-3.15}{
  \node[orbit] at (p1\a) {$p_{1,\a}$};
  \node[orbit] at (p3\a) {$p_{3,\a}$};
}
\foreach \b/\xx in {0/-3.1,1/0,2/3.1}{
  \node[orbit] at (p2\b) {$p_{2,\b}$};
}

\node[orbit] at (-5.35,-5.20) {};
\node[anchor=west,font=\scriptsize] at (-4.98,-5.20)
  {\,\,variable assignment vertex};
\node[eqv] at (1.65,-5.20) {};
\node[anchor=west,font=\scriptsize] at (2.20,-5.20)
  {solution vertex};
\end{tikzpicture}
\caption{The graph for $x_1+x_2+x_3=0$ over $\Z_3$. The dashed regions
indicate the three differently coloured variable graphs. Only their
distinguished assignment orbits and the nine equation vertices of a fourth
colour are shown. Each $q_{abc}$ is joined to $p_{1,a},p_{2,b},p_{3,c}$.}
\label{fig:z3-threevars}
\end{figure}

The corresponding solution group is
\begin{align*}
\Gamma_3(M)
&=\left\langle g_1,g_2,g_3\ \middle|\
g_i^3=e,\ [g_i,g_j]=e\ (i<j),\ g_1g_2g_3=e\right\rangle\\
&\cong\Z_3^2.
\end{align*}
In this example $G^+(Y_M)$ is classical:
$$
G^+(Y_M)\cong \widehat{\Gamma_3(M)}\cong \Z_3^2.
$$
The acting group can be identified with $L_1$ via the isomorphism
$$
\Z_3^2\longrightarrow L_1,\qquad
(a,b)\longmapsto(a,b,-a-b).
$$
For $\tau=(a,b,c)\in L_1$, where $a+b+c=0$,
$t\in\Z_3$, and $\alpha\in L_1$, the action is given by
\begin{align*}
p_{1,t}&\longmapsto p_{1,t+a},&
p_{2,t}&\longmapsto p_{2,t+b},\\
p_{3,t}&\longmapsto p_{3,t+c},&
q_{1,\alpha}&\longmapsto q_{1,\alpha+\tau}.
\end{align*}
Write $\tau_i$ for the $i$th component of $\tau$. An auxiliary vertex
on the branch for the ordered pair $(t,t+d)$ in the $i$th gadget
goes to the same position on the branch for
$(t+\tau_i,t+d+\tau_i)$. Thus the action above specifies the image
of every vertex.

For example, $\tau=(1,0,2)$ sends $q_{1,(0,0,0)}$ to $q_{1,(1,0,2)}$.
If $q_{1,\alpha}\sim p_{i,\alpha_i}$, then
$$
q_{1,\alpha+\tau}\sim p_{i,\alpha_i+\tau_i},
$$
so the incidence relation is preserved. The action on the
nine equation vertices is regular.
\end{example}

\begin{theorem}[Modular graph-realisation theorem]\label{thm:sufficient}
For every \(M\in M_{r\times n}(\Z_m)\), the coloured graph \(Y_M\) of Definition~\ref{def:graph} satisfies
\begin{equation}\label{eq:target}
 G^+(Y_M)\cong\widehat{\Gamma_m(M)}
\end{equation}
as compact quantum groups.  Consequently, there exists a finite, simple, undirected, uncoloured graph with the same quantum automorphism group.
\end{theorem}

The incidence relations give a map from the full group algebra to
the graph algebra. The action constructed in Section~\ref{sec:inverse}
gives its inverse. In the vacuous case $n=r=0$ the solution group is
trivial, the empty magic matrix has universal unital algebra $\mathbb C$,
and the one-vertex graph gives the ordinary graph realisation.

\subsection{Solution-group generators in the graph algebra}\label{sec:forwards}
Put \(A=C(G^+(Y_M))\).  Because the colours distinguish every variable gadget and every equation set, the fundamental magic unitary has block form
\begin{equation}\label{eq:U}
 U=\bigoplus_{i=1}^nV^{(i)}\oplus\bigoplus_{k=1}^rQ^{(k)}.
\end{equation}
The variable block $V^{(i)}$ acts on the entire $i$th cyclic gadget, and the equation block $Q^{(k)}$ acts on the local solutions of row $k$. Their coefficients form the matrices
\begin{align*}
(V^{(i)}_{xy})_{x,y\in V(F_m^{(i)})}
&\in M_{|V(F_m^{(i)})|}(A),\\
(Q^{(k)}_{\beta\alpha})_{\alpha,\beta\in L_k}&
\in M_{|L_k|}(A).
\end{align*}
\begin{lemma}[Spectral generators from the entire cyclic gadget]\label{lem:variable}
For each variable \(i\) there are orthogonal projections \(E_i(t)\in A\), \(t\in \Z_m\), summing to one, such that
\begin{align}
 V^{(i)}_{p_{i,s},p_{i,t}}&=E_i(s-t),\label{eq:regularE}\\
 V^{(i)}_{xy}&=\sum_{\substack{a\in \Z_m\\x=a\cdot y}}E_i(a)
 &&(x,y\in V(F_m^{(i)})).\label{eq:fullE}
\end{align}
Moreover, with \(\omega=e^{2\pi i/m}\), the element
\begin{equation}\label{eq:Gdef}
 G_i=\sum_{t\in \Z_m}\omega^t E_i(t)
\end{equation}
is a group-like unitary satisfying \(G_i^m=1\).
\end{lemma}
\begin{proof}
The diagonal block of $Ud=dU$ for colour $c_i$ is the internal adjacency
relation for $F_m^{(i)}$. By Lemma~\ref{lem:frucht} it induces a
unital $*$-homomorphism $\pi_i:C(\Z_m)\to A$. It preserves coproducts:
the fundamental coefficients of $C(G^+(F_m))=C(\Z_m)$ generate that
algebra, and their images form the corepresentation block $V^{(i)}$.
In the coproduct sum all intermediate vertices outside its colour
have zero coefficient. For the character $\chi(t)=\omega^t$ this gives
$G_i=\pi_i(\chi)$ and $\Delta(G_i)=G_i\otimes G_i$.

Let $E_i(a)=\pi_i(\delta_a)$.
The coefficient for $y\mapsto x$ is the indicator of
$\{a:x=a\cdot y\}$ on the whole vertex set. Its image is
\eqref{eq:fullE}, which restricts to \eqref{eq:regularE} on the
regular orbit. Orthogonality gives $G_i^m=1$ and Fourier inversion
gives $E_i(t)=m^{-1}\sum_{s=0}^{m-1}\omega^{-st}G_i^s$, also
when some $E_i(t)$ vanish.

\end{proof}

Fix an equation \(k\) and suppress its superscript temporarily.  Write \(S=S_k\), \(L=L_k\), and \(Q=(Q_{\beta\alpha})_{\alpha,\beta\in L}\), indexing a matrix entry by \emph{row \(\beta\), column \(\alpha\)}.  For \(i\in S\), let \(B_i\) be the incidence matrix from vertices of \(F_m^{(i)}\) to equation vertices, with \((B_i)_{x,\alpha}=1\) precisely when \(x=p_{i,\alpha_i}\).  The incidence block of $Ud=dU$ from colour $c_i$ to colour $c_k^\prime$ is $V^{(i)}B_i=B_iQ$, hence
\begin{equation}\label{eq:marginals}
 E_i(s-\alpha_i)
 =\sum_{\substack{\beta\in L\\\beta_i=s}}Q_{\beta\alpha}
 \qquad(\alpha\in L,\ s\in \Z_m).
\end{equation}

\begin{lemma}[Incidence forces commutativity and the row relation]\label{lem:incidence}
For every equation \(k\), its variable generators \(G_i\), \(i\in S_k\), commute; they satisfy \(\prod_{i\in S_k}G_i^{a_{ki}}=1\).  Moreover every coefficient of the equation magic unitary is determined by these generators:
\begin{equation}\label{eq:Qforced}
 Q^{(k)}_{\beta\alpha}
 =\prod_{i\in S_k}E_i(\beta_i-\alpha_i)
 \qquad(\alpha,\beta\in L_k).
\end{equation}
\end{lemma}
\begin{proof}
For fixed \(\alpha\), the right-hand side of \eqref{eq:marginals} is a sum of selected members of the same orthogonal family \(\{Q_{\beta\alpha}:\beta\in L\}\).  Hence all the projections \(E_i(t)\), \(i\in S\), \(t\in \Z_m\), commute with one another, giving \([G_i,G_j]=1\).

Set \(P(t)=\prod_{i\in S}E_i(t_i)\), \(t\in \Z_m^S\).  Multiplying \eqref{eq:marginals} across all \(i\in S\), and using orthogonality of the \(Q_{\beta\alpha}\), yields
\begin{equation}\label{eq:P=Q}
 P(t)=
 \begin{cases}
 Q_{\alpha+t,\alpha},&t\in L,\\
 0,&t\notin L.
 \end{cases}
\end{equation}
Indeed, every term in the product vanishes unless it uses the same \(\beta\) at each step; that \(\beta\) must equal \(\alpha+t\), and is in \(L\) precisely when \(t\in L\).  This also covers \(S=\varnothing\), for which \(L\) consists of the empty tuple and \(Q=(1)\).

Since \(L\) is the kernel of the linear form \(f_k(t)=\sum_{i\in S}a_{ki}t_i\), spectral calculus and \eqref{eq:P=Q} give
\begin{align*}
 \prod_{i\in S}G_i^{a_{ki}}
 &=\sum_{t\in \Z_m^S}\omega^{f_k(t)}P(t)
 =\sum_{t\in L}P(t)\\
 &=\sum_{\beta\in L}Q_{\beta\alpha}=1.
\end{align*}
Taking \(t=\beta-\alpha\) in \eqref{eq:P=Q} gives \eqref{eq:Qforced}.
\end{proof}

For a singleton support with row $a x_i=0$, put $d_0=\gcd(a,m)$.
Then $L=(m/d_0)\Z_m$ and \eqref{eq:marginals} at $\alpha=0$
forces $E_i(t)=0$ outside $L$. Hence $G_i^{d_0}=1$, exactly the
joint order relation imposed by $G_i^a=G_i^m=1$. A unit coefficient
forces $G_i=1$. For several variables the same marginal is an empty
sum whenever $s$ is unattained by the $i$th coordinate of $L$.
A zero row contributes one fixed vertex of its own colour, and a
variable absent from all supports retains its cyclic gadget with no
incidence condition.

By Lemmas~\ref{lem:variable}--\ref{lem:incidence}, the $G_i$
satisfy all defining relations of $\Gamma_m(M)$.

Thus there is a \(*\)-homomorphism
\begin{equation}\label{eq:Psi}
 \Psi:C^*(\Gamma_m(M))\longrightarrow A,
 \qquad\Psi(g_i)=G_i.
\end{equation}
Equations \eqref{eq:fullE} and \eqref{eq:Qforced} express every
coefficient of $U$ in terms of the $E_i(t)$, hence in terms of
the $G_i$. Thus $\Psi$ is onto.

\subsection{The solution-group action on the full graph}\label{sec:inverse}
Now start independently in \(B=C^*(\Gamma_m(M))\), with the canonical group elements \(g_i\).  Set
\begin{equation}\label{eq:ei}
 e_i(t)=\frac1m\sum_{s=0}^{m-1}\omega^{-st}g_i^s.
\end{equation}
The \(e_i(t)\) are orthogonal projections summing to one, and \(g_i=\sum_t\omega^t e_i(t)\).

\begin{lemma}[Magic unitaries on the variable gadgets]\label{lem:W}
For every variable \(i\), the formula
\begin{equation}\label{eq:W}
 W^{(i)}_{xy}=\sum_{\substack{t\in \Z_m\\x=t\cdot y}}e_i(t)
 \qquad(x,y\in V(F_m^{(i)}))
\end{equation}
defines a magic unitary preserving the \emph{complete} adjacency matrix of \(F_m^{(i)}\).  On the distinguished orbit it satisfies
\(W^{(i)}_{p_{i,s},p_{i,t}}=e_i(s-t)\).
\end{lemma}
\begin{proof}
For each fixed \(t\in \Z_m\), the matrix \(\bigl(\mathbf1_{x=t\cdot y}\bigr)_{x,y}\) is the permutation matrix of an ordinary graph automorphism of \(F_m^{(i)}\).  The spectral projections \(e_i(t)\) are mutually orthogonal and sum to one, so their weighted sum \eqref{eq:W} is a magic unitary.  It commutes with the internal adjacency matrix because each permutation matrix does.  The restriction to the regular orbit is immediate.
\end{proof}

For each equation \(k\) define, for \(\alpha,\beta\in L_k\),
\begin{equation}\label{eq:T}
 T^{(k)}_{\beta\alpha}
 =\prod_{i\in S_k}e_i(\beta_i-\alpha_i).
\end{equation}
The products are well defined because all the \(g_i\) in a fixed equation commute.

\begin{lemma}[The equation blocks are magic]\label{lem:T}
Each \(T^{(k)}\) is a magic unitary.
\end{lemma}
\begin{proof}
Write \(S=S_k\), \(L=L_k\), and \(P_k(t)=\prod_{i\in S}e_i(t_i)\).  The \(P_k(t)\) are mutually orthogonal projections whose sum over \(\Z_m^S\) is \(1\).  By the defining row relation,
\[
 \prod_{i\in S}g_i^{a_{ki}}=1.
\]
Multiply by \(P_k(t)\).  On its range, the left side is the scalar \(\omega^{\sum_i a_{ki}t_i}\).  Hence
\[
 \bigl(\omega^{\sum_i a_{ki}t_i}-1\bigr)P_k(t)=0.
\]
Since \(\omega\) is primitive, \(P_k(t)=0\) whenever \(t\notin L\).  Thus
\(\sum_{t\in L}P_k(t)=1\).

For fixed \(\alpha\in L\), the map \(\beta\mapsto\beta-\alpha\) permutes \(L\), so \(\sum_{\beta\in L}T_{\beta\alpha}=1\) and the terms are orthogonal.  The row calculation is identical, using \(\alpha\mapsto\beta-\alpha\).  All entries are projections.  Therefore \(T\) is magic, including if \(L\) has only one element.
\end{proof}

\begin{lemma}[All incidence relations, including auxiliary vertices]\label{lem:B}
For each incidence matrix \(B_i\) between \(F_m^{(i)}\) and \(Q_k\), \(i\in S_k\),
\begin{equation}\label{eq:intertwineB}
 W^{(i)}B_i=B_iT^{(k)}.
\end{equation}
Consequently the block-diagonal magic unitary
\[
 W=\bigoplus_i W^{(i)}\oplus\bigoplus_kT^{(k)}
\]
commutes with the complete adjacency matrix of \(Y_M\).
\end{lemma}
\begin{proof}
Fix \(\alpha\in L_k\).  At a distinguished vertex \(p_{i,s}\), the left-hand side of \eqref{eq:intertwineB} is
\[
 (W^{(i)}B_i)_{p_{i,s},\alpha}
 =W^{(i)}_{p_{i,s},p_{i,\alpha_i}}
 =e_i(s-\alpha_i).
\]
The right-hand side is
\begin{align*}
 (B_iT^{(k)})_{p_{i,s},\alpha}
 &=\sum_{\substack{\beta\in L_k\\\beta_i=s}}T^{(k)}_{\beta\alpha}\\
 &=\sum_{\substack{t\in L_k\\t_i=s-\alpha_i}}P_k(t)
 =e_i(s-\alpha_i).
\end{align*}
For the last equality, expand \(e_i(s-\alpha_i)\) by multiplying with the complete spectral resolutions of the other variables, then use the vanishing of \(P_k(t)\) outside \(L_k\).

If \(x\) is an auxiliary vertex of the Frucht gadget, then \((B_iT)_{x,\alpha}=0\).  The other side is also zero: the regular orbit \(\{p_{i,t}\}\) is invariant under every classical translation, so \(W^{(i)}_{x,p_{i,t}}=0\) for every \(t\).  This proves \eqref{eq:intertwineB} at \emph{all} gadget vertices.

The adjacency matrix of \(Y_M\) is symmetric.  To check the transposed incidence block, use the unitarity of the magic matrices: \(W^{(i)}B_i=B_iT^{(k)}\) implies \(B_i(T^{(k)})^*=(W^{(i)})^*B_i\); taking adjoints gives \(T^{(k)}B_i^{\mathsf T}=B_i^{\mathsf T}W^{(i)}\), exactly the required reverse block relation.  Internal gadget blocks commute by Lemma~\ref{lem:W}; equation blocks have no internal edges; all other off-diagonal blocks are zero.  Thus \(Wd=dW\) globally.
\end{proof}

Universality of the coloured graph yields a \(*\)-homomorphism
\begin{equation}\label{eq:Phi}
 \Phi:A\longrightarrow C^*(\Gamma_m(M)),
 \qquad\Phi(U_{xy})=W_{xy}.
\end{equation}

\begin{proposition}[No unwanted relations]\label{prop:inverse}
The maps \(\Psi\) from \eqref{eq:Psi} and \(\Phi\) from \eqref{eq:Phi} are mutually inverse \(*\)-isomorphisms.
\end{proposition}
\begin{proof}
On the cyclic spectral projections \(E_i(t)=V^{(i)}_{p_{i,t},p_{i,0}}\), the definition of \(\Phi\) gives \(\Phi(E_i(t))=e_i(t)\).  Therefore
\[
 (\Phi\circ\Psi)(g_i)
 =\sum_{t\in \Z_m}\omega^t\Phi(E_i(t))
 =\sum_{t\in \Z_m}\omega^t e_i(t)=g_i.
\]
Thus $\Phi\circ\Psi=\id_{C^*(\Gamma_m(M))}$. Since $\Psi$ is surjective,
this makes $\Phi$ and $\Psi$ inverse isomorphisms.
\end{proof}

\subsection{Coproduct and removal of vertex colours}\label{sec:hopf}
The isomorphism in Proposition~\ref{prop:inverse} sends the canonical
group unitary $g_i$ to $G_i$, which is group-like by Lemma~\ref{lem:variable}.
Consequently the inverse maps
intertwine the coproducts on generators. This gives \eqref{eq:target}.
Only the vertices of $Y_M$ carry colours. Apply the construction
of \cite[Definition~4.6]{vdBRS2025} to this finite vertex-coloured
graph, including any isolated vertices. Theorem~4.7 there preserves
the coproduct, and Corollary~4.8(d) gives
\[
 G^+(\operatorname{dc}(Y_M))\cong G^+(Y_M)\cong\widehat{\Gamma_m(M)} .
\]
This proves Theorem~\ref{thm:sufficient}. Corollary~\ref{cor:necessary}
gives the reverse implication in Theorem~\ref{thm:main}.

\subsection{Examples and scope}\label{sec:discussion}
\begin{remark}[Finite abelian groups]\label{cor:abelian}
Theorem~8.4 of \cite{vdBRS2025} shows that every finite classical group
is the full quantum automorphism group of a finite graph. The finite
abelian case illustrates the modular characterisation. Write
$H=\mathbb Z_{n_1}\times\cdots\times\mathbb Z_{n_k}$ with $n_i\geq2$
and take $m\geq2$ divisible by each $n_i$. Over $\mathbb Z_m$ the system
\[
 n_i x_i=0\quad(1\leq i\leq k),\qquad
 x_1+\cdots+x_k-y=0
\]
has homogeneous solution group $H$: the first equations, together with
the order-$m$ relations, impose $g_i^{n_i}=1$, while the last imposes
commutativity and determines the generator corresponding to $y$ as the
product of the $g_i$. Eliminating this generator leaves precisely the
presentation of $H$. The trivial group is realised by the one-vertex
graph. By contrast, the finite abelian binary solution groups are
precisely the elementary abelian $2$-groups.
\end{remark}

\begin{example}[A cyclic group]
The equation-free system with one variable over $\Z_m$ gives $\Z_m$.
The graph is the cyclic Frucht graph $F_m$, with symmetry group
$\Z_m\cong\widehat{\Z_m}$.
\end{example}

\begin{example}[A Klein four-group]
Over \(\Z/2\Z\), the equation \(x+y+z=0\) gives \(\Gamma_2(M)\cong \Z_2^2\).  The variable gadgets are three copies of \(K_2\).  The equation vertices are indexed by $L=\{(0,0,0),(1,1,0),(1,0,1),(0,1,1)\}$. Their incidence imposes both commutativity and the single product relation \(g_xg_yg_z=1\).  These are the variable and equation blocks of \cite[Definition~3.8 and Theorem~3.18]{vdBRS2025}.
\end{example}

\begin{example}[The mixed-order free product]
Over \(\Z/15\Z\), the system
\[
 3x=0,\qquad 5y=0
\]
has homogeneous solution group \(\langle a,b\mid a^3=b^5=1\rangle=\Z_3*\Z_5\).  Its graph contains two cyclic Frucht gadgets and two equation blocks, but no incidence equation that couples the variables.  The quantum automorphism group is therefore \(\widehat{\Z_3*\Z_5}\), while the abelianisation is \(\Z_3\times \Z_5\).  This illustrates why allowing composite moduli is materially more general than restricting to \(\mathbb F_2\).
\end{example}

For comparison, Roberson and Schmidt identify the full quantum
automorphism group of a coloured graph associated with a binary
system \cite[Theorem~3.8]{RobersonSchmidt2022}. The ordinary graph realisation
in \cite[Corollary~5.5]{vdBRS2025} also uses binary systems.
For prime-field constraints, Verdon relates operator solutions to
quantum isomorphisms between a system graph and its homogenisation
\cite[\S7.5.2]{Verdon}. Coladangelo--Stark and Slofstra--Zhang study
operator solutions over cyclic moduli
\cite{ColadangeloStark,SlofstraZhang}. Theorem~\ref{thm:main}
concerns the full quantum automorphism group of one ordinary graph
and includes a converse starting from a given Frucht dual.

\section{Obstructions to the Frucht property}\label{sec:obstructions}
\subsection{An action and the full quantum automorphism group}
The classical subgroup of a full group-dual realisation will be used
repeatedly. For a faithful action the coefficients need only generate
$C^*(\G)$, as in Section~\ref{sec:preliminaries}.

Abelianising the two algebras under a full identification gives
\begin{equation}\label{eq:na-classical-part}
 G^+(X)\cong\hG\quad\Longrightarrow\quad
 C(G(X))\cong C^*(\G_{\mathrm{ab}}).
\end{equation}
Indeed, commuting the canonical group unitaries gives the full
group algebra of $\G/[\G,\G]$. Commuting the fundamental graph
coefficients gives the algebra of functions on the classical
automorphism group. In particular $G(X)\cong\widehat{\G_{\mathrm{ab}}}$.
For finite $\G$ the two finite groups $G(X)$ and $\G_{\mathrm{ab}}$
have the same order. For perfect $\G$ the graph is asymmetric.

For an action on $X$, use the support subgroup of each orbit as in
Section~\ref{sec:magic-representations}. Label the vertex set
$V(X)=\bigsqcup_{i=1}^r\{i\}\times\widehat H_i$. Distinct orbits can
have the same associated subgroup. With this choice of labels,
\begin{equation}\label{eq:na-block-convention}
 v_{(i,\alpha),(i,\beta)}=p_{H_i,\alpha\beta^{-1}},
 \qquad \alpha,\beta\in\widehat H_i;
\end{equation}
entries between different blocks are zero. Fourier inversion and the
coefficient separation argument in Proposition~\ref{prop:rigidity}
show that the action is faithful precisely when $\langle H_1,\ldots,H_r\rangle=\G$.

\begin{lemma}[Compatible character rotations]\label{lem:na-translations}
For an action as in \eqref{eq:na-block-convention}, choose one
character $\chi_i\in\widehat H_i$ per orbit, subject to
\begin{equation}\label{eq:na-compatible-blocks}
 \chi_i|_{H_i\cap H_j}=\chi_j|_{H_i\cap H_j}\qquad(1\le i,j\le r).
\end{equation}
The map $\tau(i,\alpha)=(i,\chi_i\alpha)$ is a classical automorphism
of $X$. It embeds the group of compatible character families into $G(X)$.
\end{lemma}
\begin{proof}
For vertices $x=(i,\alpha)$ and $y=(j,\beta)$ the product
$v_{\tau(x),x}v_{\tau(y),y}=p_{H_i,\chi_i}p_{H_j,\chi_j}$ is
nonzero by Lemma~\ref{lem:intersection}. Lemma~\ref{lem:orbitals}
then gives $d_{\tau(x),\tau(y)}=d_{x,y}$. Composition multiplies
characters, and the image of the trivial character vertex in each
block determines $\chi_i$. Repeated occurrences of the same subgroup
receive the same character by \eqref{eq:na-compatible-blocks}.
\end{proof}

\begin{lemma}[Passing to a quotient action]\label{lem:na-quotient-action}
A group quotient map $q:\G\twoheadrightarrow Q$ sends a faithful
$\hG$-action on $X$ to a faithful $\widehat Q$-action on $X$.
\end{lemma}
\begin{proof}
Apply $C^*(q)$ to each coefficient of $v$. The magic, coproduct and
adjacency relations are preserved. Since $C^*(q)$ is onto, the new
coefficients generate $C^*(Q)$. The orbit blocks in the new action
are determined afresh and can refine the original ones.
\end{proof}

\subsection{The Banica--McCarthy argument for \texorpdfstring{$S_3$}{S3}}

\begin{proposition}\label{prop:na-s3}
Every faithful $\widehat{S_3}$-action on a finite graph $X$ forces
$|G(X)|\ge4$. Hence $\widehat{S_3}$ does not have the Frucht property.
\end{proposition}
\begin{proof}
The three transposition subgroups and $A_3$ are the nontrivial
abelian subgroups of $S_3$. Distinct ones intersect trivially, so
the mixed orbitals between distinct subgroup families are total
by Lemma~\ref{lem:intersection}. Faithfulness requires at least
two distinct nontrivial subgroups. By Lemma~\ref{lem:na-translations}
their characters rotate the families independently, yielding at
least four classical automorphisms. A full realisation would give
exactly two by \eqref{eq:na-classical-part}, since $(S_3)_{\rm ab}
\cong\Z_2$.
\end{proof}

One can also keep the distinct occurring subgroups as free factors.
Their free product is infinite and the same orbitals give a faithful
action of its dual, as proved below. The numerical classical bound
has a further use when the action was obtained from a quotient.

\begin{corollary}\label{cor:na-s4}
The dual of $S_4$ does not have the Frucht property.
\end{corollary}
\begin{proof}
The action on the three partitions of four letters into pairs gives
$S_4/V_4\cong S_3$. A faithful action of $\widehat{S_4}$ therefore
induces a faithful $\widehat{S_3}$-action, forcing $|G(X)|\ge4$.
But $(S_4)_{\rm ab}\cong\Z_2$, contradicting
\eqref{eq:na-classical-part} for a full realisation.
\end{proof}

\subsection{Motivating examples from total mixed orbitals}\label{sec:motivate}
The following examples repair the proof of \cite[Theorem~6.5]{BanicaMcCarthy2021}.
For $A_4$ the maximal abelian subgroups are its normal Klein four-group
and the four cyclic groups of order three. Distinct ones meet trivially.
A faithful action must occupy an order-three family, since the Klein
subgroup alone cannot generate $A_4$. It must also occupy another
family. In each family take the subgroup generated by its occurring
block subgroups. Its characters restrict compatibly to these blocks,
and the restriction family detects every nontrivial character since
the blocks generate it. Characters on different families act
independently by Lemma~\ref{lem:na-translations}. The first family
therefore gives three rotations and the second at least two. This
forces at least six classical automorphisms, whereas $(A_4)_{\rm ab}$
has order three. Thus $\widehat{A_4}$ does not have the Frucht property.

For $A_5$ the centralisers of the
three nonidentity cycle types are, up to relabelling,
\begin{equation}\label{eq:pf-a5-centralisers}
 C((12)(34))=V_4,\qquad C((123))=\langle(123)\rangle,\qquad
 C((12345))=\langle(12345)\rangle .
\end{equation}
For instance an even permutation centralising $(12)(34)$ fixes the
fifth letter and belongs to the Klein subgroup on the other four.
For a nonabelian group of order $pq$ with $p<q$ primes, each proper
nontrivial abelian subgroup has prime order. In all three examples
distinct maximal abelian groups meet trivially.

\begin{proposition}\label{prop:pf-a5-action}
Every faithful $\widehat{A_5}$-action on a finite graph $X$ forces
a nonidentity classical automorphism.
\end{proposition}
\begin{proof}
Choose a nonidentity element $a$ of an occupied block subgroup.
There is a unique maximal abelian overgroup $A$ of $\langle a\rangle$,
by \eqref{eq:pf-a5-centralisers}. Choose a character of $A$ detecting
$a$, restrict it to every block subgroup in $A$, and use the trivial
character on all other blocks. Subgroups belonging to distinct maximal abelian families have trivial intersection. Lemma~\ref{lem:na-translations} therefore gives the
required rotation. Since $A_5$ is perfect, a full realisation would have trivial
classical symmetry by \eqref{eq:na-classical-part}.
\end{proof}

\begin{corollary}\label{cor:pf-a5-quotient}
If a perfect discrete group $\G$ maps onto $A_5$, no faithful
$\hG$-action on a finite graph can have a classically asymmetric
graph as its underlying graph. In particular $\hG$ is not Frucht.
\end{corollary}
\begin{proof}
The quotient action is faithful by Lemma~\ref{lem:na-quotient-action}.
Apply Proposition~\ref{prop:pf-a5-action}. Perfectness forces
asymmetry for a full realisation by \eqref{eq:na-classical-part}.
\end{proof}
In particular $2I\cong\mathrm{SL}(2,5)\cong 2\cdot A_5$, the binary
icosahedral group of order $120$, is perfect and maps onto $A_5$.
Thus its dual cannot act faithfully on a classically asymmetric graph,
and cannot be the full quantum automorphism group of any graph.
This settles both possibilities discussed by Banica and the author
in \cite[\S6, final two paragraphs]{BanicaMcCarthy2021}.
\begin{example}\label{ex:pf-free-product}
For every perfect group $\Lam$, the free product $A_5*\Lam$ is
perfect and retracts onto $A_5$. Its dual is excluded by
Corollary~\ref{cor:pf-a5-quotient}.
\end{example}

\subsection{The CA obstruction from the occurring families}

Call a nonabelian group \emph{CA} if the centraliser of each
nonidentity element is abelian. Each nonidentity element then
belongs to just one maximal abelian subgroup, its centraliser.

\begin{proposition}\label{prop:ca-family}
Suppose $\widehat Q$ acts faithfully on a finite graph and $Q$ is
finite nonabelian CA. For each maximal abelian group $A$ containing
a nontrivial block subgroup let
\[
 K_A=\langle H_i:1\ne H_i\le A\rangle,\qquad L=\mathop{*}_{A}K_A .
\]
Then $\widehat L$ acts faithfully on the same graph with the same
orbitals, and $\prod_A\widehat K_A$ embeds in its classical
automorphism group.
\end{proposition}
\begin{proof}
Put each nontrivial $H_i$ in its own family's factor $K_A$ and
retain the singleton blocks. Within a factor, intersections are
exactly the old intersections. Across two factors the old and new
intersections are both trivial. By Lemma~\ref{lem:intersection}
the lifted Fourier coefficients have the same zero products as the
original ones. In particular every mixed orbital across families
is total. The orbital criterion gives an action on the same $X$.
Its coefficients generate $C^*(L)$ by the definition of $K_A$ and
Fourier inversion. The natural quotient $L\to Q$ recovers the
original blocks. Abelianising $L$ gives $\prod_A K_A$; its character
group acts by the rotations in Lemma~\ref{lem:na-translations}.
Faithfulness on the families follows because their $H_i$ generate
the respective $K_A$.
\end{proof}

At least two factors occur, since the $H_i$ generate the nonabelian
group $Q$. For nonidentity $a,b$ in different factors the reduced
length of $(ab)^n$ is $2n$. Hence $L$ is infinite and a graph
admitting this action has infinite-dimensional quantum automorphism
algebra. This excludes every finite dual admitting $Q$ as a quotient.
Independently, the character rotations exclude a full realisation
with perfect source, even an infinite one. In particular the
finite obstructions for $A_4,A_5$ and the nonabelian groups of
order $pq$ follow from the same lift.

\subsection{CCT groups and their commuting subgroups}

\begin{definition}\label{def:na-cct}
A nonabelian finite group $Q$ is \emph{centre commutative-transitive},
or \emph{CCT}, if the centraliser
\[
 C_Q(a)=\{b\in Q:ab=ba\}
\]
is abelian for every $a\notin Z(Q)$. This condition is also called CA
in some terminology. Here the condition concerns \emph{noncentral}
elements, not all nonidentity elements.
\end{definition}

A nonabelian CA group has trivial centre and is CCT. For a CCT
group the common centre may survive in every factor of the lift.

For example, the dihedral group
$D_8=\langle r,s\mid r^4=s^2=1,\ srs=r^{-1}\rangle$ is CCT.
Its centre is $\{1,r^2\}$. The noncentral rotations have centraliser
$\langle r\rangle$, and a reflection $r^js$ has centraliser
$\{1,r^2,r^js,r^{j+2}s\}$. These groups are abelian. Nevertheless
the nonidentity central element $r^2$ has centraliser $D_8$, which
is nonabelian. This illustrates why the qualification in the
definition matters.

\begin{lemma}\label{lem:na-maximal-abelian}
Let $Q$ be a nonabelian finite CCT group and put $Z=Z(Q)$.
Every noncentral element $a$ belongs to a unique maximal abelian
subgroup, namely $C_Q(a)$. Every maximal abelian subgroup contains
$Z$, and distinct maximal abelian subgroups intersect exactly in $Z$.
\end{lemma}

\begin{proof}
Every abelian subgroup containing $a\notin Z$ lies in its abelian
centraliser, proving uniqueness. Maximal abelian subgroups contain $Z$,
since adjoining $Z$ preserves commutativity. Two such maximal
subgroups sharing a noncentral element are its centraliser and hence
coincide.
\end{proof}

\begin{proposition}[Keeping the abelian pieces separate]\label{prop:na-completion}
Let $A_1,\ldots,A_s$ be all the maximal abelian subgroups of a
nonabelian finite CCT group $Q$, and let $Z=Z(Q)$. Form
\begin{equation}\label{eq:na-central-amalgam}
 E=(A_1*\cdots*A_s)/
 \left\langle\!\left\langle
 j_i(z)j_j(z)^{-1}:z\in Z,\ 1\le i,j\le s
 \right\rangle\!\right\rangle,
\end{equation}
where $j_i$ denotes the inclusion into the free product. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a quotient map $p:E\twoheadrightarrow Q$ that restricts
to the given inclusion on each factor. Each factor embeds in $E$.
\item The common copy of $Z$ is central in $E$, and
\begin{equation}\label{eq:na-free-quotient}
 E/Z\cong(A_1/Z)*\cdots*(A_s/Z).
\end{equation}
\item There is a map $\lambda:Q\to E$ with $p\lambda=\id_Q$ that
restricts to a homomorphism on every abelian subgroup of $Q$.
\item If $a\in A_i\setminus Z$ and $b\in A_j\setminus Z$ with
$i\ne j$, then $\lambda(a)\lambda(b)$ has infinite order.
\end{enumerate}
\end{proposition}

\begin{proof}
The inclusions $A_i\to Q$ agree on $Z$ and cover $Q$, hence give a
quotient map $p:E\to Q$. As $p$ restricts to the original inclusion on
each factor, the maps $A_i\to E$ are injective. The shared copy of $Z$
commutes with every factor and so is central. Killing it leaves precisely
the internal relations of the quotients $A_i/Z$ and no relations between
different factors. This gives \eqref{eq:na-free-quotient} by the
universal property of the free product.

Define $\lambda$ by the common inclusion on $Z$, and elsewhere by the
inclusion of the unique maximal abelian group containing the element.
Its restriction to any abelian subgroup is a homomorphism and
$p\lambda=\id$. For $a,b$ as in (iv), their cosets are nonidentity
letters in distinct factors of $E/Z$. Every positive power of their
product is reduced and nonempty \cite[Chapter~I]{Serre1980Trees}.
Thus $\lambda(a)\lambda(b)$ has infinite order in $E$.
\end{proof}

For $Q=S_3$ this completion has four factors, one for each maximal
abelian subgroup. The action-specific free product in
Proposition~\ref{prop:ca-family} uses just the occupied groups.

\subsection{Lifting the local relations}

The construction just made can be used because both solution-group
relations and the Fourier-block product test only involve commuting
subgroups. The following lemma records both uses, with the maps made
explicit. It will also be applied to $A_7$ in the next section.

\begin{lemma}[Lifting commuting subgroups]\label{lem:na-local-lift}
Let $p:E\twoheadrightarrow Q$ be a quotient map, and let $S\subseteq Q$
contain $1$ and be closed under inversion and multiplication of
commuting elements. Suppose that $\lambda:S\to E$ satisfies
\begin{equation}\label{eq:na-local-lift-laws}
 \lambda(1)=1,\qquad p\lambda(a)=a,\qquad
 \lambda(ab)=\lambda(a)\lambda(b)\quad(ab=ba,\ a,b\in S).
\end{equation}
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\G=\Gamma_m(M)$ and $q:\G\twoheadrightarrow Q$ sends every
defining generator into $S$, then there is a homomorphism
$s:\G\to E$ satisfying $ps=q$ and
$s(g_i)=\lambda(q(g_i))$.
\item If $\widehat Q\curvearrowright X$ is a faithful action whose
Fourier-block subgroups $H_1,\ldots,H_r$ lie in $S$, then
\[
 L=\langle\lambda(H_1),\ldots,\lambda(H_r)\rangle\le E
\]
has a faithful dual action on the same graph, lifting the given
$\widehat Q$-action through $p|_L$.
\item If the action in (ii) was induced by
$q:\G\twoheadrightarrow Q$ from an identification
$G^+(X)\cong\hG$, there is a quotient map $s:\G\twoheadrightarrow L$
with $ps=q$.
\end{enumerate}
\end{lemma}

\begin{proof}
First, whenever $H\le Q$ is abelian and contained in $S$, the laws
\eqref{eq:na-local-lift-laws} make $\lambda|_H$ a homomorphism. It
is injective, since applying $p$ recovers each element of $H$.
Also, commuting elements of $S$ have commuting lifts: applying the
last law in both orders gives
$\lambda(a)\lambda(b)=\lambda(ab)=\lambda(ba)=\lambda(b)\lambda(a)$.

For (i), put $a_i=q(g_i)$ and propose $s(g_i)=\lambda(a_i)$.
The cyclic subgroup generated by $a_i$ lies in $S$, and
$a_i^m=1$, so $\lambda(a_i)^m=1$. For a support $S_k$ of a row of
$M$, the elements $a_i$, $i\in S_k$, commute. The subgroup they
generate lies in $S$, by the closure assumptions. On this subgroup
$\lambda$ is a homomorphism. Hence their lifts commute, and
\[
 \prod_{i\in S_k}\lambda(a_i)^{M_{ki}}
 =\lambda\left(\prod_{i\in S_k}a_i^{M_{ki}}\right)
 =\lambda(1)=1.
\]
All three types of defining relation of $\Gamma_m(M)$ are therefore
satisfied. The universal property of its presentation gives $s$.
Both $ps$ and $q$ send each $g_i$ to $a_i$, so $ps=q$.

For (ii), set $\widetilde H_i=\lambda(H_i)$. The preceding injectivity
identifies $H_i$ with $\widetilde H_i$. Their intersections are also
preserved, and both inclusions are worth checking. If
$h\in H_i\cap H_j$, the single value $\lambda(h)$ belongs to both
lifted subgroups. Thus
\[
 \lambda(H_i\cap H_j)\subseteq\widetilde H_i\cap\widetilde H_j.
\]
Conversely, if $x=\lambda(h)=\lambda(k)$ with $h\in H_i$ and
$k\in H_j$, applying $p$ gives $h=k$. Thus $h\in H_i\cap H_j$ and
$x\in\lambda(H_i\cap H_j)$. Consequently
\begin{equation}\label{eq:na-lifted-intersections}
 \widetilde H_i\cap\widetilde H_j=\lambda(H_i\cap H_j).
\end{equation}

For $\chi\in\widehat H_i$, define a character on the lifted subgroup by
\[
 \widetilde\chi(\lambda(h))=\chi(h)\qquad(h\in H_i).
\]
This is well defined and multiplicative because $\lambda|_{H_i}$ is
an isomorphism onto its image. Replace each Fourier projection by
\[
 p_{\widetilde H_i,\widetilde\chi}
 =\frac1{|H_i|}\sum_{h\in H_i}\overline{\chi(h)}\lambda(h).
\]
Using the same vertex labels as before produces a block diagonal
magic unitary $\widetilde u$ over $C^*(L)$, with zero entries between
different blocks. It is a corepresentation because each block is the
regular Fourier corepresentation of the finite abelian group
$\widetilde H_i$.

By \eqref{eq:na-lifted-intersections}, two transported characters
agree on an intersection precisely when their original characters
agree on the original intersection. Lemma~\ref{lem:intersection}
therefore gives
\[
 p_{H_i,\chi}p_{H_j,\eta}=0
 \quad\Longleftrightarrow\quad
 p_{\widetilde H_i,\widetilde\chi}
 p_{\widetilde H_j,\widetilde\eta}=0.
\]
Pairs involving an off-block zero coefficient vanish in both
matrices. Thus all corresponding pairs of coefficients have the
same vanishing pattern. Lemma~\ref{lem:orbitals} transfers $ud=du$
to $\widetilde u d=d\widetilde u$, proving graph preservation.

The action is faithful. Indeed, for $h\in H_i$, Fourier inversion gives
\[
 \lambda(h)=\sum_{\chi\in\widehat H_i}
 \chi(h)p_{\widetilde H_i,\widetilde\chi}.
\]
The coefficients therefore generate every $\widetilde H_i$ and hence
$C^*(L)$. Finally, applying $C^*(p|_L)$ to the displayed Fourier
projection recovers $p_{H_i,\chi}$. This verifies that the action
lifts the original one. Since the $H_i$ generate $Q$, $p|_L$ is onto.

For (iii), identify $C(G^+(X))$ with $C^*(\G)$. Universality applied
to $\widetilde u$ gives a surjective homomorphism
\[
 \rho:C^*(\G)\longrightarrow C^*(L)
\]
sending the fundamental coefficients to those of $\widetilde u$.
It preserves coproducts: on a fundamental coefficient both sides of
the coproduct identity equal
$\sum_z\widetilde u_{vz}\otimes\widetilde u_{zw}$, and these
coefficients generate the source. Moreover
\[
 C^*(p|_L)\rho=C^*(q),
\]
since both maps agree on every fundamental coefficient.

A compact-quantum-group morphism between discrete duals is induced
by a group homomorphism. In this situation this can also be read
directly from the algebraic Hopf algebras. The map $\rho$ sends
$\mathbb C\G$ into $\mathbb CL$ and sends a group element to a
group-like element. The only group-like elements of $\mathbb CL$
are the elements of $L$: if $v=\sum c_\ell\ell$ and
$\Delta(v)=v\otimes v$, comparing the coefficients of
$\ell\otimes k$ for $\ell\ne k$ shows that at most one coefficient
is nonzero, and the diagonal coefficient and counit then make that
coefficient equal to one. Thus $\rho(g)=s(g)$ for a group
homomorphism $s:\G\to L$.

The coefficient image generates $C^*(L)$, so $s$ is onto. More
explicitly, if $s(\G)$ were a proper subgroup, the coefficient
functional at an element $\ell\notin s(\G)$, obtained from the
regular representation of $L$, would vanish on $C^*(s(\G))$ but
not on $\ell$. That subalgebra could not equal $C^*(L)$.
The identity of $C^*$-algebra maps above now gives $ps=q$ on group
elements, as required.
\end{proof}

\begin{theorem}[The finite CCT quotient obstruction]\label{thm:na-finite-cct}
Let $\G$ be a finite group with a nonabelian finite CCT quotient $Q$.
Then $\G$ is not a homogeneous modular solution group, and $\hG$
does not have the Frucht property.
\end{theorem}

\begin{proof}
Use $p:E\to Q$ and $\lambda:Q\to E$ from
Proposition~\ref{prop:na-completion}. They satisfy
Lemma~\ref{lem:na-local-lift} with $S=Q$.

Suppose first that $\G=\Gamma_m(M)$ and let $q:\G\twoheadrightarrow Q$
be the quotient. The lemma gives a homomorphism $s:\G\to E$ sending
each defining generator to its specified lift. The elements $q(g_i)$
generate the nonabelian group $Q$. They therefore cannot all lie in
one maximal abelian subgroup. Since every central element belongs
to all such subgroups, there must be two generator images
$a\in A_i\setminus Z$ and $b\in A_j\setminus Z$ with $i\ne j$.
Both $\lambda(a)$ and $\lambda(b)$ belong to $s(\G)$. Their product
has infinite order by Proposition~\ref{prop:na-completion}(iv),
contradicting finiteness of $s(\G)$.

There is also a direct proof of the Frucht assertion. If
$G^+(X)\cong\hG$, the quotient $q$ induces a faithful
$\widehat Q$-action. Its abelian block subgroups generate $Q$, so
their union again contains noncentral elements $a,b$ in different
maximal abelian subgroups. The lifted group $L$ in
Lemma~\ref{lem:na-local-lift}(ii) contains
$\lambda(a)\lambda(b)$ and is therefore infinite. Part (iii)
would make it a quotient of the finite group $\G$, a contradiction.
Equivalently, the universal graph algebra $C^*(\G)$ would have an
infinite-dimensional quotient $C^*(L)$.
\end{proof}

\subsection{Compatible local characters}

The block characters in the $A_5$ argument can be assembled into a
single function on $A_5$: use a character on one maximal abelian
subgroup and the trivial character on every other one. Such a
function is multiplicative on commuting elements, but need not be
a character of the whole nonabelian group. Additive notation makes
this distinction convenient to use in linear-system presentations.

\begin{definition}\label{def:pf-local-character}
For a finite group $Q$, a \emph{compatible local character} is a
function $f:Q\to\mathbb Q/\Z$ satisfying
\[
 f(1)=0,\qquad f(ab)=f(a)+f(b)\quad\text{whenever }ab=ba.
\]
Write
\begin{equation}\label{eq:pf-kernel-set}
 K(Q)=\{a\in Q:f(a)=0\text{ for every compatible local character }f\}.
\end{equation}
\end{definition}

Equivalently, $f$ is a homomorphism on each abelian subgroup, with
the resulting homomorphisms agreeing on intersections. Every
character of a finite abelian group has root-of-unity values, so
the isomorphism
$\mathbb Q/\Z\to\{z\in\mathbb C:z^n=1\text{ for some }n\ge1\}$,
$t+\Z\mapsto e^{2\pi it}$, translates this definition into the
circle-valued characters used in the Fourier projections.

For example, on $S_3$ set $f((12))=\tfrac12+\Z$ and set $f$ equal
to zero on every other element. This is additive on each cyclic
subgroup, and hence on every commuting pair. It is not a group
homomorphism: $(12)(23)$ is a $3$-cycle, whereas
$f((12))+f((23))=\tfrac12+\Z$. Thus the adjective ``local'' is
substantive. Perfectness rules out global characters, but does not
rule out these functions on the group itself.

There is an intrinsic group behind these functions. Take the colimit
in the category of groups over all inclusions among the abelian
subgroups of $Q$. In the notation of \cite{Okay} it has presentation
\begin{equation}\label{eq:N2}
 N_2(Q)=\langle [a]\ (a\in Q)\mid [a][b]=[ab]\quad(ab=ba)\rangle .
\end{equation}
Indeed, giving a homomorphism out of this group is exactly giving
homomorphisms on the abelian subgroups agreeing on intersections.
There is an evaluation homomorphism $[a]\mapsto a$ and a set map
$\nu:Q\to N_2(Q)_{\rm ab}$ sending $a$ to the class of $[a]$.
Consequently the local characters form
$\Hom(N_2(Q)_{\rm ab},\mathbb Q/\Z)$ and $K(Q)=\nu^{-1}(0)$:
the abelianisation is generated by finitely many elements of finite
order, and characters separate points of a finite abelian group.
In topological language $N_2(Q)=\pi_1 B(2,Q)$, where the simplices
of $B(2,Q)$ are tuples of pairwise commuting elements \cite{Okay}.

The amalgam in Section~\ref{sec:amalgam} depends on which block
subgroups occur in an action. Here all abelian subgroups enter.
The involution system $U_2(Q)$ in \eqref{eq:pf-u2-presentation}
uses only involutions and their Klein triples. Their distinct sets
of local relations are important, for example in
Proposition~\ref{prop:odd-extra}.

Several properties of $K(Q)$ follow directly from the definition.
It contains $1$ and is closed under inverses and products of
commuting elements. For example, $f(a^{-1})=-f(a)$ and
$f(ab)=0+0=0$ when $a,b\in K(Q)$ commute. It is also invariant
under conjugation: for $x\in Q$, the function
$a\mapsto f(xax^{-1})$ is again a compatible local character.
These observations do not assert that $K(Q)$ is a subgroup; the
definition does not control products of noncommuting elements.

\begin{proposition}[The perfect quotient obstruction]\label{prop:pf-local-obstruction}
Let $q:\G\twoheadrightarrow Q$ be a quotient map onto a finite
group, with $\G$ perfect.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\G=\Gamma_m(M)$, then $q(g_i)\in K(Q)$ for every
defining generator $g_i$.
\item If $G^+(X)\cong\hG$, then every Fourier-block subgroup of
the induced $\widehat Q$-action is contained in $K(Q)$.
\end{enumerate}
In either case $K(Q)$ generates $Q$. Thus, if
$\langle K(Q)\rangle\ne Q$, neither situation is possible.
\end{proposition}

\begin{proof}
For (i), fix a compatible local character $f$. Assign to each
defining generator the element $f(q(g_i))$ of the additive abelian
group $\mathbb Q/\Z$. The assignment respects the order relation:
the restriction of $f$ to the cyclic subgroup generated by
$q(g_i)$ is a homomorphism, and $q(g_i)^m=1$, so
$m f(q(g_i))=0$.

Commutator relations are automatically satisfied in an abelian
target. For a support $S_k$ of a row of $M$, the elements
$q(g_i)$, $i\in S_k$, generate an abelian subgroup of $Q$.
The function $f$ is a homomorphism on that subgroup, so
\[
 \sum_{i\in S_k}M_{ki}f(q(g_i))
 =f\left(\prod_{i\in S_k}q(g_i)^{M_{ki}}\right)
 =f(1)=0.
\]
Thus every relation of $\Gamma_m(M)$ is respected and the
assignment extends to a homomorphism
\[
 \G\longrightarrow\mathbb Q/\Z.
\]
Every commutator is killed by this homomorphism. Since $\G$ is
perfect, the homomorphism is trivial. In particular,
$f(q(g_i))=0$ for every $i$. The choice of $f$ was arbitrary,
which proves $q(g_i)\in K(Q)$.

For (ii), take the faithful quotient action from
Lemma~\ref{lem:na-quotient-action}, and write its block subgroups
as $H_1,\ldots,H_r$. For any compatible local character $f$, put
\[
 \chi_i(h)=\exp(2\pi i f(h))\qquad(h\in H_i).
\]
Each $\chi_i$ is a character, and their restrictions agree on
intersections because they come from the single function $f$.
Lemma~\ref{lem:na-translations} produces a graph automorphism
translating each block by $\chi_i$.

The full quantum automorphism group is $\hG$ and $\G$ is perfect,
so $G(X)=1$. The translation must therefore be the identity.
Its restriction to every block is the identity only if $\chi_i=1$.
The exponential map on $\mathbb Q/\Z$ is injective, so this means
$f(h)=0$ for every $h\in H_i$. Varying $f$ proves $H_i\subseteq K(Q)$.

Finally, in (i) the elements $q(g_i)$ generate $Q$, because $q$
is onto. In (ii) the block subgroups generate $Q$, by faithfulness
of the quotient action. Thus $K(Q)$ generates $Q$ in either case.
\end{proof}

There is an action statement behind part (ii), independent of any
Frucht hypothesis: if a faithful $\widehat Q$-action is on an
asymmetric graph, all its block subgroups must lie in $K(Q)$.
Consequently $\langle K(Q)\rangle\ne Q$ forbids \emph{any}
faithful action on an asymmetric graph. Proposition
\ref{prop:pf-local-obstruction} uses perfectness of the source
precisely to ensure that a Frucht realisation would be asymmetric.

\begin{corollary}[The perfect CCT quotient obstruction]\label{cor:pf-cct-perfect}
If a perfect discrete group $\G$ has a nonabelian finite CCT
quotient $Q$, then $\G$ is not a homogeneous modular solution
group and $\hG$ does not have the Frucht property. No finiteness
assumption on $\G$ is required. Moreover, every faithful
$\widehat Q$-action on a finite graph forces nontrivial classical symmetry.
\end{corollary}

\begin{proof}
Put $Z=Z(Q)$. Fix a maximal abelian subgroup $A$ of $Q$ and a
homomorphism $\chi:A/Z\to\mathbb Q/\Z$. Define
\[
 f(a)=\begin{cases}\chi(aZ),&a\in A,\\0,&a\notin A.\end{cases}
\]
On $A$ this is a homomorphism. If $B$ is any other maximal
abelian subgroup, $A\cap B=Z$ by
Lemma~\ref{lem:na-maximal-abelian}; on that intersection $\chi$
vanishes. Therefore $f|_B=0$, which is also a homomorphism.
Every commuting pair is contained in a maximal abelian subgroup,
so $f$ is a compatible local character.

Given $a\notin Z$, choose its unique maximal abelian overgroup
$A$. The coset $aZ$ is nonidentity in the finite abelian group
$A/Z$, so a character $\chi$ can be chosen with $\chi(aZ)\ne0$.
The resulting $f$ detects $a$. Hence $K(Q)\subseteq Z$ and
$\langle K(Q)\rangle\subseteq Z\ne Q$. Apply Proposition
\ref{prop:pf-local-obstruction} and the following action observation.
If an asymmetric graph admitted a faithful $\widehat Q$-action,
all block subgroups would lie in $K(Q)\subseteq Z$, and could
not generate the nonabelian group $Q$.
\end{proof}

Thus a nonabelian finite CCT quotient obstructs realisation whenever
the source is finite or perfect. For finite sources the obstruction is an
infinite-order lifted word. For perfect sources it is a character on commuting
subgroups.
\section{The smallest nonabelian Frucht dual}\label{sec:nonabelian-minimum}

The least order of a nonabelian finite group $\G$ for which $\hG$ has
the Frucht property is $32$. An example attaining this order is the
Mermin--Peres solution group, the plus-type extraspecial group
$2_+^{1+4}$. The same group is a smallest nonabelian finite homogeneous
modular solution group.

\subsection{Excluding the orders below thirty-two}

The required small-order group-theoretic result is the following
precise consequence of \cite[Corollary~2.6 and Proposition~2.7]{PolizziSabatino2022}:
\begin{quote}
Among nonabelian finite groups of order strictly less than $32$, the
only group which is not CCT is $S_4$.
\end{quote}
The cited corollary restricts the possible orders of a non-CCT group
of order at most $32$ to $24$ and $32$. The cited proposition says
that the only non-CCT group of order $24$ is $S_4$. Together they give the stated exclusion below $32$.

The exceptional group really is not CCT: $(1234)$ and $(12)(34)$
both centralise the noncentral element $(13)(24)$, but do not commute
with each other. This exception has already been dealt with by
Corollary~\ref{cor:na-s4}.

\begin{corollary}\label{cor:na-below32}
No nonabelian finite group of order less than $32$ is a homogeneous
modular solution group, and none of their duals has the Frucht property.
\end{corollary}

\begin{proof}
For a CCT group, apply Theorem~\ref{thm:na-finite-cct} to the identity
quotient. For $S_4$, the quotient $S_4\twoheadrightarrow S_3$ has a
nonabelian CCT target: nonidentity centralisers in $S_3$ are cyclic
of order two or three. The same theorem excludes a solution-group
presentation of $S_4$. Its Frucht exclusion also follows from the
more concrete Banica--McCarthy argument in Corollary~\ref{cor:na-s4}.
\end{proof}

\subsection{The homogeneous Mermin--Peres system}

Write $M$ for the six-by-nine binary incidence matrix of the three rows
and three columns of the magic square, and $b=(0,0,0,0,0,1)^{\mathsf T}$.
The group of the signed square is the real two-qubit Pauli group
\cite[Proposition~6.10 and Corollary~6.6]{ColadangeloStark}. In this
convention the scalar subgroup is $\{I,-I\}$. The two real Pauli
involutions on one qubit generate $D_8$. The two qubit factors
commute and intersect in their common scalar subgroup, so their
central product is $D_8\circ D_8=2_+^{1+4}$, of order $8^2/2=32$.

To put this example in the convention of Definition~\ref{def:solution},
use \cite[Lemma~5.4]{vdBRS2025}:
\begin{equation}\label{eq:na-magic-matrix}
 M^\sharp=\begin{pmatrix}M&\bbone+b&\bbone\\0&1&1\end{pmatrix}.
\end{equation}
The last row makes the two new involutions equal, say to $J$. The last
column occurs in every original row, so $J$ commutes with every square
generator. The two added entries cancel in a row with $b_k=0$ and leave
one $J$ in the row with $b_k=1$. Conversely the central sign in the
signed square satisfies these homogeneous relations. Thus
$\Gamma_2(M^\sharp)$ is precisely the group just identified.
\begin{theorem}\label{thm:na-minimum32}
The least order of a nonabelian finite homogeneous modular solution
group is $32$. The least order of a nonabelian finite group whose
dual has the Frucht property is also $32$. Both minima are attained
by the Mermin--Peres group $2_+^{1+4}$.
\end{theorem}

\begin{proof}
The preceding homogenisation gives a nonabelian binary solution group of
order $32$, and \cite[Corollary~5.5]{vdBRS2025} realises its dual on an
ordinary graph. Corollary~\ref{cor:na-below32} excludes all smaller orders.
\end{proof}
\section{The smallest nontrivial perfect Frucht dual}\label{sec:perfect-minimum}

A group $\G$ is \emph{perfect} if $[\G,\G]=\G$, or equivalently
if its abelianisation is trivial. Equation
\eqref{eq:na-classical-part} explains the relevance of this condition:
if the full quantum automorphism group of a finite graph is the dual
of a perfect group, the graph has no nonidentity classical automorphism.
The aim of this section is to identify the least order of a nontrivial
finite perfect example. It is $3420$, attained uniquely by
$\operatorname{PSL}(2,19)$.
The quotient obstructions account for the smaller perfect groups in
Appendix~\ref{app:perfect-census}. Two further steps are needed:
a restriction on the images of generators in $A_7$, and a proof that
the binary system for $\operatorname{PSL}(2,19)$ presents that group.
\subsection{Local characters for five simple quotients}

The next five groups are not excluded merely by applying the CCT
condition to the group itself. For these specific groups, explicit
local characters give the needed stronger obstruction.
Here $\operatorname{PSL}(2,q)$ denotes the group of determinant-one
$2\times2$ matrices over the finite field $\mathbb F_q$, modulo
its scalar matrices; $A_6$ is the group of even permutations of
six letters. Only the five particular groups displayed below
are needed.

\begin{lemma}\label{lem:pf-five-quotients}
For
\[
 Q=\operatorname{PSL}(2,7),\quad A_6,\quad
 \operatorname{PSL}(2,11),\quad\operatorname{PSL}(2,13),\quad
 \operatorname{PSL}(2,17),
\]
the set $K(Q)$ equals $\{1\}$.
\end{lemma}

\begin{proof}[Computer-assisted proof]
It suffices to detect representatives of all nonidentity conjugacy classes.
List the elements of $Q$ as $q_0=1,q_1,\ldots,q_{n-1}$. For a positive integer $d$, an
array of residues $(v_0,\ldots,v_{n-1})$ defines
\[
 f(q_i)=\frac{v_i}{d}+\Z.
\]
It is a compatible local character exactly when
\begin{equation}\label{eq:pf-array-test}
 v_0=0,\qquad v_i+v_j-v_k\equiv0\pmod d
 \quad\text{whenever }q_iq_j=q_jq_i=q_k.
\end{equation}
These are finite linear congruences. For each commuting pair the
row has coefficients $1,1,-1$ at the indicated positions, with
coincident positions collected. The rows with $q_i=q_j$ must not
be discarded: they express $f(q_i^2)=2f(q_i)$.

The files \texttt{group\_}\emph{n}\texttt{.json} give explicit
permutation models and their element orderings. They are obtained
from $\texttt{PerfectGroup(IsPermGroup,}n\texttt{,1)}$ in GAP
4.12.1. Their orders and simplicity are checked in GAP. The short
script \texttt{local\_models.g} also constructs isomorphisms from
the supplied permutation models to both their catalogue entries
and the named groups, using \texttt{PSL(2,q)} or
\texttt{AlternatingGroup(6)}. Thus the name of a target is not
inferred solely from its order. The files
\texttt{local\_characters\_}\emph{n}\texttt{.json} give the arrays,
their moduli and the conjugacy representatives they detect.

The verification script reconstructs the permutation group generated
by the supplied elements and checks that it has exactly the listed
elements. It computes conjugacy classes and enumerates every pair
$q_i,q_j$ with $i\le j$, testing commutativity by permutation
multiplication. For every commuting pair it evaluates
\eqref{eq:pf-array-test} for every supplied array. Thus it does not
trust a previously supplied list of commuting pairs. All arithmetic
is exact integer arithmetic; NumPy is used only to perform array
indexing for permutations efficiently.

The following table gives the results. The
moduli are listed with multiplicity, one per supplied function.
\begin{center}
\small
\begin{tabular}{lrrrrl}
$Q$&$n$&Classes&Functions&Commuting pairs&Moduli\\\hline
$\operatorname{PSL}(2,7)$&168&6&4&588&$4,4,3,7$\\
$A_6$&360&7&5&1440&$4,4,3,3,5$\\
$\operatorname{PSL}(2,11)$&660&8&6&2970&$2,2,3,5,11,11$\\
$\operatorname{PSL}(2,13)$&1092&9&4&5460&$2,3,7,13$\\
$\operatorname{PSL}(2,17)$&2448&11&4&14688&$8,8,9,17$
\end{tabular}
\end{center}
The class counts include the identity class. The unordered commuting
pair counts include equal elements and pairs containing the identity.

For each nonidentity conjugacy-class representative, at least one
array has a nonzero residue at its position. This suffices to prove
the assertion for every group element. Indeed, if $f(a)\ne0$ and
$a=xbx^{-1}$, the compatible local character
$h\mapsto f(xhx^{-1})$ detects $b$. Equivalently, $K(Q)$ is a union
of conjugacy classes. Thus no nonidentity conjugacy class meets
$K(Q)$, proving $K(Q)=\{1\}$.
\end{proof}

The use of moduli larger than two has a simple explanation that
does not involve a change of the solution-group problem. On a
cyclic subgroup $\langle a\rangle$ of order four, the character
$f(a)=\tfrac14+\Z$ detects $a^2$, since $f(a^2)=\tfrac12+\Z$.
Every homomorphism from this cyclic group to $\Z_2$ kills $a^2$.
Restricting the auxiliary character search to binary values would
therefore miss some available detections. These functions are
tools for obstructing a presentation over \emph{any} modulus.

The \href{https://github.com/JPMcCarthy101/frucht-duals}{repository} contains the arrays for these five groups and five further checks. The command \texttt{python3 computations/verify\_local\_characters.py}
checks the arrays on the explicit permutation models. The GAP script
\texttt{computations/local\_models.g} identifies the five models above
with the named simple groups.

By Proposition~\ref{prop:pf-local-obstruction}, a perfect group
with any one of these five quotients cannot be a homogeneous
modular solution group or a Frucht dual. In particular the covers
$3.A_6$ and $6.A_6$ are excluded via $A_6$. No assumption that
arbitrary extensions of a negative example remain negative is used.

\subsection{The involution system of van Dobben de Bruyn, Roberson and Schmidt}

The remaining smaller simple quotient, $A_7$, needs a different
argument. It will be useful first to recall the binary construction
from \cite[Definition~6.1]{vdBRS2025}, retaining its notation for the
indexing sets. For a finite group $Q$, put
\[
 O_2(Q)=\{a\in Q:a^2=1,\ a\ne1\},
\]
and let $T_2(Q)$ consist of the three-element sets
$\{a,b,c\}\subseteq O_2(Q)$ whose elements commute and satisfy
$abc=1$. Equivalently, each such set is
$\{a,b,ab\}$ for distinct commuting involutions $a,b$.
It is the set of nonidentity elements of a Klein four-subgroup.

Define the incidence matrix
\begin{equation}\label{eq:pf-incidence-system}
 M_Q\in M_{|T_2(Q)|\times|O_2(Q)|}(\Z_2),
 \qquad (M_Q)_{T,a}=\begin{cases}1,&a\in T,\\0,&a\notin T.
 \end{cases}
\end{equation}
Thus its variables are $x_a$, $a\in O_2(Q)$, and its equations are
$x_a+x_b+x_{ab}=0$ for the Klein triples. Denote its homogeneous
solution group by
\[
 U_2(Q):=\Gamma_2(M_Q).
\]
This is the
group written $\Gamma(M_Q,0)$ in \cite{vdBRS2025}. The generators
here are denoted $g_a$, in accordance with Definition~\ref{def:solution}.

\begin{lemma}\label{lem:pf-involution-presentation}
The group $U_2(Q)$ has the presentation
\begin{equation}\label{eq:pf-u2-presentation}
 \left\langle g_a\ (a\in O_2(Q))\ \middle|\
 g_a^2=1,\quad g_ag_bg_c=1\ (\{a,b,c\}\in T_2(Q))
 \right\rangle,
\end{equation}
using any one ordering of each triple. The assignment $g_a\mapsto a$
gives a homomorphism
\[
 p_Q:U_2(Q)\longrightarrow Q
\]
whose image is the subgroup generated by $O_2(Q)$.
\end{lemma}

\begin{proof}
The presentation in Definition~\ref{def:solution} additionally
lists pairwise commutators for generators in each row. Those
commutators already follow from the relations displayed here.
If involutions $x,y,z$ satisfy $xyz=1$, then $xy=z$ and
$yx=(xy)^{-1}=z^{-1}=z$. Thus $x,y$ commute, and their product
$z$ commutes with each of them. Conversely, the solution-group
relations certainly imply the square and triple relations. The
two presentations are therefore equivalent. This also shows that
the choice of order in a triple makes no difference.

The target elements $a$ satisfy every displayed relation, by the
definition of $T_2(Q)$. The universal property gives $p_Q$, and
its image is exactly the subgroup generated by their images.
This is the canonical map of \cite[Corollary~6.3]{vdBRS2025}.
\end{proof}

For instance, when $Q=V_4=\{1,a,b,c\}$, the system has one
equation $x_a+x_b+x_c=0$. The presentation eliminates $g_c=g_ag_b$
and forces $g_a,g_b$ to commute, so $U_2(V_4)\cong V_4$.
Such an identification is not automatic for other groups. The
published result for $A_7$ is $U_2(A_7)\cong3.A_7$, not $A_7$.
This difference will itself provide the obstruction for the quotient
$A_7$.

There is an earlier computation of the same $A_7$ presentation in
the geometry literature: \cite[Proposition~6.2.1]{IS2002} attributes
the identification $R(\mathcal I(A_7))=3\cdot A_7$ to Pasechnik.
There all involutions and all Klein four-subgroups are used, so its
point-line presentation is exactly \eqref{eq:pf-u2-presentation}.
The following obstruction requires a further argument for
\emph{all} modular presentations.

\subsection{Restricting the allowable images in \texorpdfstring{$A_7$}{A7}}

\begin{lemma}\label{lem:pf-a7-characters}
Every element of $A_7$ other than the identity and the involutions
is detected by a compatible local character. Consequently
\[
 K(A_7)\subseteq\{1\}\cup O_2(A_7).
\]
\end{lemma}

\begin{proof}
The possible nonidentity cycle types, ignoring fixed points, are
\[
 \begin{array}{c|l}
 \text{order}&\text{cycle types}\\\hline
 2&(2)(2)\\
 3&(3),\ (3)(3)\\
 4&(4)(2)\\
 5&(5)\\
 6&(3)(2)(2)\\
 7&(7).
 \end{array}
\]
This list is obtained by partitioning seven letters into disjoint
cycles and retaining even permutations. The required constructions
therefore concern only orders $3,4,5,6,7$.

First recall an elementary fact about primary components. If $a$
has finite order and $p$ is a prime, there is a unique decomposition
within $\langle a\rangle$ into commuting elements
$a=a_p a_{p'}$, where $a_p$ has $p$-power order and $a_{p'}$ has
order coprime to $p$. To obtain it, write $|a|=p^e r$ with
$p\nmid r$ and choose an exponent congruent to $1$ modulo $p^e$
and $0$ modulo $r$; that power of $a$ is $a_p$. If $p\nmid|a|$,
put $a_p=1$. For example, for an element of order six,
$a_2=a^3$ and $a_3=a^4$.

For commuting $a,b$, the subgroup $\langle a,b\rangle$ is finite
abelian. Its $p$-primary and prime-to-$p$ subgroups give a direct
product decomposition, so
\begin{equation}\label{eq:pf-primary-product}
 (ab)_p=a_p b_p.
\end{equation}
Therefore an additive function on commuting $p$-elements extends
to a compatible local character on the whole group by evaluating
it on $a_p$. No claim that $a\mapsto a_p$ is a homomorphism on a
nonabelian group is needed.

Consider the prime three. For each cyclic subgroup $C$ generated
by a single $3$-cycle, choose independently a character
$\chi_C:C\to\tfrac13\Z/\Z$. An element of $3$-power order in
$A_7$ is either $1$, a single $3$-cycle, or a product of two disjoint
$3$-cycles. Define $f_3(1)=0$ and, for its disjoint cycle
decomposition, set
\[
 f_3(c_1\cdots c_k)=\sum_{j=1}^k\chi_{\langle c_j\rangle}(c_j),
 \qquad k=1\text{ or }2.
\]
The disjoint cycles are unique up to order, so the definition is
unambiguous.

To verify additivity, let $x,y$ be commuting $3$-elements. The
abelian $3$-group $B=\langle x,y\rangle$ acts on the seven letters.
An orbit has size a power of three, by the orbit--stabiliser
formula, and cannot have size nine. Thus its orbits have sizes
one or three. On a three-point orbit the image is the cyclic
group of order three, and the restrictions of $x,y,xy$ are powers
of the same $3$-cycle. The character attached to that cyclic
subgroup is additive. Summing over the orbits gives
$f_3(xy)=f_3(x)+f_3(y)$. By \eqref{eq:pf-primary-product},
$a\mapsto f_3(a_3)$ is a compatible local character on $A_7$.

To detect a prescribed nonidentity $3$-element, choose a nonzero
character on one of its cycle subgroups and choose the zero
character on the other, if present. Thus its value does not
cancel. An element of order six has a nonidentity $3$-primary
component, so this construction also detects every such element.

For $p=5$ or $7$, the centraliser in $A_7$ of an element of order
$p$ is its cyclic subgroup $C$. In the order-five case a possible
permutation of the two fixed letters is odd; in the order-seven
case there are no fixed letters. Fix such a $C$ and a faithful
character $\chi:C\to\tfrac1p\Z/\Z$. On $p$-elements set the
function equal to $\chi$ on $C$ and zero outside $C$.

Here is the additivity check, including the case where the product
enters $C$. If $x,y$ commute and any one of $x,y,xy$ is a
nonidentity element of $C$, then the other two commute with that
element. They therefore lie in its centraliser $C$. Additivity
then follows from $\chi$. If none of the three has a nonzero
value, additivity is the equality $0+0=0$. Composing with the
$p$-primary component gives a compatible local character detecting
the prescribed order-five or order-seven element.

Finally, an element $a$ of order four has type $(4)(2)(1)$.
Its centraliser in $S_7$ consists of a power of the $4$-cycle and
a power of the disjoint transposition. Such a permutation is
even exactly when those two powers have the same parity. Hence
$C_{A_7}(a)=\langle a\rangle=:C$, a cyclic group of order four.
Choose $\chi:C\to\mathbb Q/\Z$ with $\chi(a)=\tfrac12+\Z$.
Its value on $a^2$ is zero. Extend $\chi$ by zero to the other
$2$-elements of $A_7$.

For commuting $2$-elements $x,y$, if any of the three values on
$x,y,xy$ is nonzero, the corresponding element is a generator
of $C$ and has centraliser $C$. Thus $x,y$ both lie in $C$, where
the function is additive. Otherwise all three values are zero.
This proves additivity on commuting $2$-elements. Composing with
$a\mapsto a_2$ gives the final required local character.
\end{proof}

The lemma has a specific consequence for a perfect solution group
mapping onto $A_7$: every defining generator has image either $1$
or an involution. For a Frucht realisation of a perfect group, it
says that each abelian block subgroup of the quotient action has
exponent at most two. In both situations it becomes possible to
lift through the involution system $U_2(A_7)$.

\begin{proposition}[The \texorpdfstring{$A_7$}{A7} quotient obstruction]
\label{prop:pf-a7-obstruction}
Let $\G$ be a finite perfect group admitting a quotient map onto
$A_7$. If $\G$ is a homogeneous modular solution group, or if
$\hG$ has the Frucht property, then $7560$ divides $|\G|$.
In particular, $A_7$ and $2.A_7$ have neither property.
\end{proposition}

\begin{proof}
The published input is that $U_2(A_7)$ is perfect and has order
$7560$, and is identified with the triple cover $3.A_7$;
see \cite[Theorem~6.6 and Remark~6.9]{vdBRS2025}. The precise
properties of the canonical map needed here can be deduced from
these two assertions, without assuming an unspecified property
of a cover.

The involutions generate $A_7$. Indeed, every $3$-cycle can be
written as a product of two double transpositions by choosing two
further letters; for example
$(123)=((12)(45))((23)(45))$. Since $3$-cycles generate $A_7$,
Lemma~\ref{lem:pf-involution-presentation} makes
\[
 p:U_2(A_7)\twoheadrightarrow A_7
\]
surjective. Its kernel $N$ has order $7560/2520=3$.

This kernel is central. Conjugation on $N\cong\Z_3$ gives a
homomorphism $U_2(A_7)\to\Aut(N)\cong\Z_2$. A homomorphism
from a perfect group to an abelian group is trivial, so every
element of $U_2(A_7)$ commutes with every element of $N$.
The extension does not split. A group-homomorphic section
$\sigma:A_7\to U_2(A_7)$ would have image disjoint from $N$,
and every element would be a product of an element of $N$ and
one of $\sigma(A_7)$. Centrality of $N$ would give
\[
 U_2(A_7)\cong N\times A_7.
\]
Projection onto $N$ would then be a nontrivial abelian quotient,
contradicting perfectness of $U_2(A_7)$.

Put $S=\{1\}\cup O_2(A_7)$ and define
\[
 \lambda(1)=1,\qquad \lambda(a)=g_a\quad(a\in O_2(A_7)).
\]
Then $p\lambda(a)=a$. The set $S$ is closed under inversion and
products of commuting elements. To check the local product law
for $\lambda$, there are only three cases. A product involving
$1$ is immediate. If the two involutions are equal, their product
and the product of their lifts are both $1$. If they are distinct
and commute, they belong to the Klein triple $\{a,b,ab\}$ and
the relation $g_ag_bg_{ab}=1$ gives
$\lambda(a)\lambda(b)=\lambda(ab)$. Thus the hypotheses of
Lemma~\ref{lem:na-local-lift} are all satisfied.

Let $q:\G\twoheadrightarrow A_7$ be the prescribed quotient.
Proposition~\ref{prop:pf-local-obstruction} and
Lemma~\ref{lem:pf-a7-characters} put either the defining generator
images, or the block subgroups of the induced action, inside $S$.
The appropriate part of Lemma~\ref{lem:na-local-lift} gives
$s:\G\to U_2(A_7)$ satisfying $ps=q$. For the Frucht case this
can also be obtained by first using Corollary~\ref{cor:necessary}
and applying the solution-group part of the argument.

It remains to check that the lift is onto; this is not a general
property of a lifted map. Let $L=s(\G)$. Since $p(L)=A_7$ and
$N$ has prime order three, either $L\cap N=1$ or $N\subseteq L$.
In the first case $p|_L$ is an isomorphism onto $A_7$, and its
inverse followed by inclusion would be a section of $p$, already
ruled out. In the second case, given $u\in U_2(A_7)$, choose
$\ell\in L$ with $p(\ell)=p(u)$. Then
$u\ell^{-1}\in N\subseteq L$, so $u\in L$. Hence
$L=U_2(A_7)$ and $s$ is onto. Since $\G$ is finite, the order
formula for this quotient map gives $7560\mid|\G|$.
The orders of $A_7$ and $2.A_7$ are $2520$ and $5040$, respectively,
so both are excluded.
\end{proof}

This is a lifting obstruction, not a conclusion obtained merely
from the failure of the Frucht property for $A_7$. In fact the
positive group $3.A_7$ has the excluded group $A_7$ as a quotient.
The local restriction on allowable images and the nonexistence
of a section are the two additional ingredients that make the
order-divisibility conclusion possible.

\subsection{Identifying the \texorpdfstring{$\operatorname{PSL}(2,19)$}{PSL(2,19)} solution group}

For $Q=\operatorname{PSL}(2,19)$, van Dobben de Bruyn, Roberson and Schmidt
computed that $U_2(Q)$ is perfect \cite[Remark~6.10]{vdBRS2025}.
Its order can be determined from the same involution presentation.

\begin{proposition}\label{prop:pf-psl219-identification}
For $Q=\operatorname{PSL}(2,19)$, the canonical homomorphism
\[
 p_Q:U_2(Q)=\Gamma_2(M_Q)\longrightarrow Q
\]
is an isomorphism. In particular $\Gamma_2(M_Q)$ is a finite
perfect group of order $3420$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
The target $Q=\operatorname{SL}(2,\mathbb F_{19})/\{\pm I_2\}$ has order
$19(19^2-1)/2=3420$. Testing for nonidentity elements whose square is the
identity in this quotient gives $171$ involutions. The sets
$\{a,b,ab\}$ for distinct commuting involutions $a,b$ give $285$ Klein
triples, counting each triple once. Thus the original presentation in
Lemma~\ref{lem:pf-involution-presentation} has $171$ named generators $g_a$,
the $171$ square relations $g_a^2=1$, and one relation $g_ag_bg_{ab}=1$
for each of the $285$ triples.

Evaluation $g_a\mapsto a$ maps onto the subgroup generated by all the
involutions of $Q$. This is a nontrivial normal subgroup of the simple
group $Q$, so $p_Q$ is surjective.

For the upper bound, enumerate the right cosets of the trivial subgroup
using these $456$ relators \cite[Reference Manual, \S47.6]{GAP2022}.
Starting at the identity, each new label represents the word read to
reach it. A square relation reverses a generator step, and two sides
of a Klein triangle determine the third. If the same generator at one
label has two successors, their labels must be identified. These steps
give equalities of words in $U_2(Q)$. The enumeration closes with
$3420$ surviving labels and a transition for every generator at every
label. Since the generators are involutions, every word can be read
from the identity and equals the representative at its final label. Hence
\begin{equation}\label{eq:pf-todd-upper-bound}
  3420=|Q|\le |U_2(Q)|\le3420.
\end{equation}
The surjection is an isomorphism, and $U_2(Q)$ is perfect.
\end{proof}

The original enumeration is in \texttt{computations/psl219\_decisive.g}.
Its recorded deductions can be replayed with
\texttt{python3 computations/check\_gap\_trace.py}.

\subsection{The final exclusions and the minimum}

One elementary CCT verification completes the table. It is
included to avoid importing a general classification of
centralisers in projective linear groups.

\begin{lemma}\label{lem:pf-psl28-cct}
The group $\operatorname{PSL}(2,8)$ is CCT.
\end{lemma}

\begin{proof}
In characteristic two, a scalar determinant-one matrix
$aI_2$ has $a^2=1$, hence $a=1$. Therefore
$\operatorname{PSL}(2,8)=\operatorname{SL}(2,\mathbb F_8)$,
and every nonidentity element is a nonscalar $2\times2$ matrix.

For any nonscalar matrix $A$ on a two-dimensional vector space,
there is a vector $v$ for which $v,Av$ are linearly independent.
Otherwise every line would be $A$-invariant; applying this to
two basis vectors and their sum would force their eigenvalues
to agree and make $A$ scalar. Now let $B$ commute with $A$.
Write $Bv=\alpha v+\beta Av$. Then
\[
 B(Av)=A(Bv)=\alpha Av+\beta A^2v.
\]
Thus $B$ and $\alpha I+\beta A$ agree on the basis $v,Av$,
and $B=\alpha I+\beta A$. All matrices commuting with $A$
therefore lie in the commutative algebra $\mathbb F_8[A]$.
In particular the group of determinant-one matrices commuting
with $A$ is abelian. This applies to every nonidentity element,
and proves the stated CCT condition.
\end{proof}

\begin{theorem}[The smallest nontrivial finite perfect example]
\label{thm:pf-minimum3420}
The least order of a nontrivial finite perfect homogeneous
modular solution group is $3420$. Up to isomorphism, the unique
group attaining this order is $\operatorname{PSL}(2,19)$, with
the binary presentation $\Gamma_2(M_{\operatorname{PSL}(2,19)})$.

The same group is the unique smallest nontrivial finite perfect
group whose dual has the Frucht property. Equivalently, $3420$
is the least order of a nontrivial finite group $\G$ for which
$\hG$ is the full quantum automorphism group of a classically
asymmetric finite graph.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:pf-psl219-identification} gives the finite
perfect homogeneous binary solution group of order $3420$.
The binary realisation theorem
\cite[Theorem~5.2]{vdBRS2025} supplies a finite graph with its
dual as full quantum automorphism group. The graph is
classically asymmetric by \eqref{eq:na-classical-part}.

For a smaller nontrivial perfect group, use its row in
Table~\ref{tab:pf-census}. The $A_5$ and
$\operatorname{PSL}(2,8)$ quotients are CCT, by
\eqref{eq:pf-a5-centralisers} and Lemma~\ref{lem:pf-psl28-cct},
so Corollary~\ref{cor:pf-cct-perfect} applies. For each of the
five quotients in Lemma~\ref{lem:pf-five-quotients},
$K(Q)=\{1\}$, so Proposition~\ref{prop:pf-local-obstruction}
applies. The remaining row is $A_7$, excluded by
Proposition~\ref{prop:pf-a7-obstruction}, since $7560$ does
not divide $2520$. These arguments exclude both a homogeneous
modular solution-group presentation and the Frucht property
for every smaller class. The unique perfect catalogue entry
at order $3420$ proves uniqueness at the minimum.

Finally, for finite $\G$, equation
\eqref{eq:na-classical-part} says that a full dual
realisation is classically asymmetric if and only if
$\G_{\mathrm{ab}}=1$, that is, if and only if $\G$ is perfect.
This gives the last formulation.
\end{proof}

The positive example uses the binary graph realisation. The smaller
classes are excluded for every modulus by the quotient arguments above.
\section{Further examples and applications}\label{sec:further}

\subsection{The Monster and three-point lines}

Let $\mathcal S=(P,\mathcal L)$ be a finite incidence system with three
distinct points on every line. Its universal representation group is
\[
 R(\mathcal S)=
 \langle x_p\ (p\in P)\mid x_p^2=1,\quad x_px_qx_r=1\
       (\{p,q,r\}\in\mathcal L)\rangle .
\]
On a line, $x_px_q=x_r=(x_px_q)^{-1}=x_qx_p$. Thus its three
generators commute and the order chosen for that line is immaterial.
If $M_{\mathcal S}$ is the line-by-point incidence matrix, this proves
the identity of presentations
\[
 R(\mathcal S)=\Gamma_2(M_{\mathcal S}).
\]
In particular \cite[Corollary~5.5]{vdBRS2025} realises the dual of
$R(\mathcal S)$ as the full quantum automorphism group of a finite
ordinary graph. The realising graph is constructed from the binary
system. It need not be the point graph or the incidence graph of
$\mathcal S$.

\begin{corollary}\label{cor:monster}
There are classically asymmetric finite graphs with full quantum
automorphism groups $\widehat{\mathbb M}$ and $\widehat{2\cdot\mathbb B}$,
where $\mathbb M$ and $\mathbb B$ denote the Monster and Baby Monster.
\end{corollary}
\begin{proof}
Take the point-line truncations of the respective $2$-local parabolic
geometries. Ivanov, Pasechnik and Shpectorov identify their universal
representation groups as $\mathbb M$ and $2\cdot\mathbb B$,
respectively \cite{IPS1996} (also \cite[Theorem~7.1.3]{IS2002}).
Apply the incidence-matrix construction
above. Both groups are perfect, so the classical parts of their duals are trivial
by \eqref{eq:na-classical-part}.
\end{proof}

Here is the incidence condition in the Monster case. The points are
the $2$-central involutions, namely class $2B$, with centraliser of
shape $2_+^{1+24}.\mathrm{Co}_1$. Put $Q(t)=O_2(C_{\mathbb M}(t))$,
the largest normal $2$-subgroup of that centraliser. Three distinct
points $t,u,v$ are a line precisely when $tuv=1$ and each point
belongs to the other two points' groups $Q(\cdot)$
\cite[\S7.1, preceding Lemma~7.1.1]{IS2002}. This selects the prescribed Klein four-subgroups.
Only the lines of this geometry enter its defining presentation.

\begin{center}
\small
\begin{tabular}{lll}
Point-line system & Universal group & Identification\\\hline
Petersen-type geometry of $J_4$ & $J_4$ & \cite{IS1997}\\
All involutions and Klein triples of $M_{22}$ & $3\cdot M_{22}$ &
 \cite[Prop.~6.3.5]{IS2002}\\
$\mathrm{Co}_2$, class $2B$ and its pure Klein triples & $\mathrm{Co}_2$ &
 \cite[Prop.~6.5.7]{IS2002}\\
$\mathrm{Co}_1$, class $2A$ and its pure Klein triples & $\mathrm{Co}_1$ &
 \cite[Prop.~6.6.3]{IS2002}
\end{tabular}
\end{center}
Each row gives a further perfect Frucht dual. A pure Klein triple has
all three involutions in the indicated class. In the $J_4$ geometry
the point and line subgroups have orders two and four and their
normalisers contain a Sylow $2$-subgroup. For the two central covers
appearing here and in Corollary~\ref{cor:monster}, the conclusion
concerns the cover itself.

\subsection{Alternating groups}

Write $\pi_n:U_2(A_n)\to A_n$ for the natural map. Van Dobben de Bruyn,
Roberson and Schmidt proved perfectness for $n\ge7$, computed the
groups for $n=7,8$, and asked whether $\pi_n$ is an isomorphism for
every $n\ge8$ \cite[Theorem~6.7 and Remark~6.9]{vdBRS2025}. The local argument below needs only the degree-eight identification.
There is also a short way to reproduce that base case. Of the $315$
involutions of $A_8$, take the $15$ nonidentity elements of $E=V_4\times
V_4$ acting on two disjoint four-sets, with the regular Klein group on
each. Their named generators form a subgroup of order $16$: the Klein
relations give the entire multiplication table of $E$, and evaluation
maps onto $E$. Use these generators as subgroup generators in the
original presentation with $1645$ Klein triples. The enumeration
described in Appendix~\ref{app:perfect-census} closes on $1260$ cosets,
giving $|U_2(A_8)|\le16\cdot1260=20160$. The natural map onto $A_8$
attains this bound. Both the published calculation and the subgroup-index
calculation are supplied in the repository.

\begin{theorem}\label{thm:alternating}
For every $n\ge8$, the natural map $\pi_n$ is an isomorphism. In
particular $\widehat{A_n}$ is the full quantum automorphism group of
a classically asymmetric finite graph.
\end{theorem}
\begin{proof}
Write $A(B)$ for the even permutations supported on a set $B$ of
eight letters. The presentation \eqref{eq:pf-u2-presentation} gives
a homomorphism $U_2(A(B))\to U_2(A_n)$ sending each named involution
to the generator with the same name. The computed group $U_2(A_8)$
has order $|A_8|$ by \cite[Remark~6.9]{vdBRS2025}. Its natural map
is onto, since double transpositions generate $A_8$ (their conjugacy
class generates a nontrivial normal subgroup). Thus the natural map is
invertible, also on relabelling the letters. Composing its inverse
with the preceding homomorphism gives
\[
 s_B:A(B)\longrightarrow U_2(A_n),\qquad
 s_B(t)=g_t\quad(t\text{ an involution in }A(B)).
\]
Its composite with $\pi_n$ is inclusion.

Compose permutations from right to left. For $i=3,\dots,n$ let
$a_i=(1\,2\,i)$. To lift it, choose two spare letters $e,f$ outside
$\{1,2,i\}$ and set
\[
 h_i=g_{(1\,2)(e\,f)}\,g_{(2\,i)(e\,f)} .
\]
Any two choices of spare pair involve at most seven letters in total
with $1,2,i$. Extend their union to an eight-set $B$. Both expressions
equal $s_B(a_i)$, so $h_i$ is independent of the choice. In particular,
on every eight-set containing $1,2,i$, the element $s_B(a_i)$ is $h_i$.

Carmichael's presentation of $A_n$ on the $a_i$ has relators $a_i^3$
and $(a_i a_j)^2$ for distinct $i,j$ \cite[\S48]{Carmichael}.
An eight-set containing $1,2,i,j$ witnesses both relators for their
lifts under $s_B$. Hence $a_i\mapsto h_i$ defines a homomorphism
$s:A_n\to U_2(A_n)$ with $\pi_ns=\id$.

It remains to show that $s$ reaches the named generators. For a
double transposition $t$, choose an eight-set $B$ containing its
support and $1,2$; these occupy at most six letters. The elements
$a_i$ for $i\in B\setminus\{1,2\}$ generate $A(B)$, and $s$ and
$s_B$ agree on all of them. Thus $s(t)=s_B(t)=g_t$.
Any involution of $A_n$ is a product $t_1\cdots t_k$ of disjoint
double transpositions, obtained by pairing its transpositions.
For $j\ge2$ the prefix $t_1\cdots t_{j-1}$ and $t_j$ are distinct
commuting involutions, so their Klein triple gives
$g_{t_1\cdots t_j}=g_{t_1\cdots t_{j-1}}g_{t_j}$. Induction now
puts every $g_t$ in the image of $s$ and gives $s\pi_n=\id$.
The graph assertion follows from \cite[Corollary~5.5]{vdBRS2025}
and perfectness.
\end{proof}

\subsection{An odd-order family}

An odd-order group generated by involutions is trivial. Thus even the
cyclic group of order three separates modular presentations from binary
ones. Its dual, and that of the nine-element group in
Figure~\ref{fig:z3-threevars}, are classical. The following systems
give nonclassical finite examples at odd order.

\begin{proposition}\label{prop:odd-extra}
For every odd prime $p$, the extraspecial group of order $p^5$ and
exponent $p$ has a homogeneous solution-group presentation over
$\mathbb F_p$. In particular the dual of $3_+^{1+4}$, of dimension
$243$, has the Frucht property and has no binary solution-group
presentation on its group side.
\end{proposition}
\begin{proof}
Use nine variables $a,b,c,d,u,v,r,s,w$ and the five rows
\begin{equation}\label{eq:odd-five}
 \begin{aligned}
 a+c-u&=0, & b+d-v&=0,\\
 a+d-r&=0, & b+c-s&=0,\\
 u+v-w&=0. &&
 \end{aligned}
\end{equation}
Use the same letters for the group generators. In a row $x+y-z=0$
the generator $z$ is the product $xy$, with $[x,y]=1$.
Conversely these two conditions imply all the row relations,
including $z^p=1$ if $x^p=y^p=1$. Eliminating the five auxiliaries
therefore gives precisely the presentation on $a,b,c,d$ with
$p$th powers one, with $\langle a,b\rangle$ commuting elementwise
with $\langle c,d\rangle$, and with $[ac,bd]=1$.

Use $[x,y]=xyx^{-1}y^{-1}$ in this calculation. Cross commutation
gives
\[
 1=[ac,bd]=[a,b][c,d],\qquad z=[a,b]=[c,d]^{-1}.
\]
Thus $z$ belongs to both commuting factors. It is central and
$z^p=[a^p,b]=1$. Every word collects to
$a^i b^j c^k d^\ell z^h$, $0\le i,j,k,\ell,h<p$,
which gives the upper bound $p^5$ in the universal group.

For equality, give $\mathbb F_p^4\times\mathbb F_p$ the multiplication
\[
 (x,t)(y,s)=(x+y,t+s+x_1y_2-x_3y_4).
\]
Bilinearity gives associativity. The four standard basis vectors at
height zero satisfy the reduced presentation. The commutator of the first two is $(0,1)$, and that of the last two is
$(0,-1)$, so they generate all $p^5$ elements. This quotient meets
the upper bound. Its commutator form on $\mathbb F_p^4$ is
nondegenerate, hence the centre and the derived group both equal the
last coordinate. All elements have $p$th power one because
$\binom p2=0$ in $\mathbb F_p$. Its Frattini subgroup, generated by
commutators and $p$th powers, is consequently the same central
subgroup of order $p$. This identifies the extraspecial group and
proves the graph assertion by Theorem~\ref{thm:sufficient}.
\end{proof}

The centre here is produced by a commutator. No variable is required
to represent a prescribed nontrivial scalar in an inhomogeneous
equation. This distinction matters in odd characteristic, where
the proposed extension of the magic-square self-testing argument
does not work \cite{ColadangeloStark}. There is also a different
group attached to the same extraspecial group $E$: the colimit
$N_2(E)$ of \eqref{eq:N2} maps onto $E$ with kernel of order $p$
\cite[Theorem~3.8 and the extraspecial example]{Okay}. Equation
\eqref{eq:odd-five} selects only five local relations; its group
is $E$. In particular $243$ is an upper bound for the least odd order of
a finite nonabelian homogeneous modular solution group. Whether it is the
least such order remains open here.

\section*{Origins, AI assistance and verification}\label{sec:origins}
Banica and the author developed the orbital method for forcing classical
graph symmetries \cite[\S\S5--6 and Proposition~8.1]{BanicaMcCarthy2021}.
The author's notes in circulation on 6 November 2026 give his arguments
for $A_4$ and $A_5$. His motivating examples also included nonabelian
groups of order $pq$ and the obstruction from a quotient onto $A_5$. The stabiliser argument
for $A_5$ is the starting point for the families of abelian subgroups in
Section~\ref{sec:motivate}.

The author asked for the cross-orbit Fourier product test, proposed the
converse from a given graph, and suggested allowing other cyclic moduli
and using a Frucht graph for each variable. By 9 November, work with
ChatGPT had developed the intersection calculation, universal amalgam,
multiplication-table system and the two inverse maps in the modular
graph construction. The magic square and the published $3\cdot A_7$
example supplied benchmarks for the two order questions.

In the investigations of 21--27 November, ChatGPT developed the general
central-amalgam and local-character proofs under the author's direction
and carried out the finite-group calculations for the perfect minimum.
The November records distinguish the initial projective-group tests from
the later coset enumerations. In early December the investigation also
connected the sporadic examples to published representation theorems
and developed the alternating-group argument and the odd-prime construction.
The 9 December revision completed the wider census with the
$\operatorname{PSL}(2,23)$ calculation. The author directed the editorial
review of 12 December. The accompanying \href{https://github.com/JPMcCarthy101/frucht-duals/blob/main/provenance/chronology.md}{chronology}
records the available sources and the limits of the model information. The author's personal
verification of the entire paper is ongoing.

\section*{Acknowledgements}
The author thanks Teo Banica for helpful discussions concerning this paper,
and Simon Schmidt for pointing out the issue described in Section~3.1.

\appendix

\section{Census of perfect groups}\label{app:perfect-census}

\subsection{The census needed for minimality}

Every nontrivial finite perfect group has a nonabelian simple
quotient. Indeed, choose a maximal proper normal subgroup $N$.
The quotient by $N$ is simple. It is also perfect, since the
image of a commutator subgroup is the commutator subgroup of
the image. An abelian perfect group is trivial, so this nontrivial
simple quotient is nonabelian. This observation explains why
the quotient obstructions above can account for many different
perfect groups at once.

Completeness of the list of groups is a separate matter. The
perfect-group catalogue of Holt--Plesken, with the subsequent
work and verification described by Hulpke, is used for that
purpose \cite{HoltPlesken1989,Hulpke2022,PerfGrpCatalogue}.
In the range relevant here it is a complete list up to
isomorphism. A catalogue identifier $(n,k)$ means the $k$-th
perfect group of order $n$ in this catalogue, accessed in GAP
as $\texttt{PerfectGroup(IsPermGroup,}n\texttt{,}k\texttt{)}$.
It is not a SmallGrp identifier.

\begin{lemma}[The census needed for minimality]\label{lem:pf-census}
There are thirty nontrivial perfect isomorphism classes of order
less than $3420$, occurring in twenty distinct orders. They are
exactly the classes in Table~\ref{tab:pf-census}. There is one
perfect isomorphism class of order $3420$.
\end{lemma}

\begin{proof}
For each integer $2\le n\le3420$, read
$\texttt{NumberPerfectGroups}(n)$ from the complete catalogue.
Construct every entry indexed by
$1\le k\le\texttt{NumberPerfectGroups}(n)$, and verify that its
order is $n$ and its commutator subgroup is the whole group.
For each entry, enumerate its normal subgroups and form the
nontrivial simple quotients. The groups used here are concrete
finite permutation groups, so these are calculations with exact
permutations, rather than order guesses for arbitrary presentations.

The script \texttt{census\_minimum.g} performs these operations
and prints each identifier, its catalogue name and the orders
of its nontrivial simple quotients. At each simple quotient
order in Table~\ref{tab:pf-census}, the catalogue identifies the
simple group uniquely; this gives the displayed group names.
The output has thirty entries below $3420$ and exactly one
at $3420$. Grouping those entries by the indicated quotient
gives the table, including every catalogue index in every
displayed range.

The external classification is what makes this exhaustive.
Checking that the listed groups exist and are perfect would
not, on its own, prove that no other perfect groups have
been omitted. The computation reads every catalogue entry
in the entire order interval, rather than beginning with a
list of familiar simple groups and selected covers.
\end{proof}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{l >{\raggedright\arraybackslash}p{7.0cm} l r}
Simple quotient&Perfect-catalogue identifiers $(n,k)$&Obstruction&Classes\\\hline
$A_5$&$(60,1),(120,1),(960,1\text{--}2),$
 $(1920,1\text{--}7),(3000,1)$&CCT&12\\
$\operatorname{PSL}(2,7)$&$(168,1),(336,1),(1344,1\text{--}2),$
 $(2688,1\text{--}3)$&Local characters&7\\
$A_6$&$(360,1),(720,1),(1080,1),(2160,1)$&Local characters&4\\
$\operatorname{PSL}(2,8)$&$(504,1)$&CCT&1\\
$\operatorname{PSL}(2,11)$&$(660,1),(1320,1)$&Local characters&2\\
$\operatorname{PSL}(2,13)$&$(1092,1),(2184,1)$&Local characters&2\\
$\operatorname{PSL}(2,17)$&$(2448,1)$&Local characters&1\\
$A_7$&$(2520,1)$&$A_7$ lift&1\\\hline
&&&30
\end{tabular}
\caption{Every nontrivial perfect group of order below $3420$,
counted once. An index range represents one isomorphism class per
index. In particular $(1080,1)=3.A_6$ and $(2160,1)=6.A_6$.}
\label{tab:pf-census}
\end{table}

For example, the seven different groups of order $1920$ are
not being replaced by one representative of that order. Each
has its own catalogue index and a quotient isomorphic to $A_5$,
so the same proved obstruction applies separately to all seven.
Similarly, identifying a quotient of order $360$ as $A_6$
handles both $3.A_6$ and $6.A_6$, as well as the other entries
in that row.

\subsection{The remaining interval up to order $7560$}

The same catalogue computation, extended over the closed range
$2\le n\le7560$, gives $55$ isomorphism classes. Thirty occur below
$3420$, and the unique class at $3420$ is positive. The remaining
$24$ are listed individually below. The middle column gives the
catalogue's structure string, using its own extension notation;
the pair $(n,k)$ distinguishes even groups with similar descriptions.
The accompanying CSV gives this information for all $55$ entries.

\begingroup\small
\begin{longtable}{r r l l}
Order & $k$ & PerfGrp structure & Result and witness\\\hline\endhead

3600 & 1 & \texttt{A5 x A5} & No, CCT quotient $A_5$\\
3840 & 1 & \texttt{A5 ( 2\textasciicircum{}4 E 2\textasciicircum{}1 A ) C 2\textasciicircum{}1 I} & No, CCT quotient $A_5$\\
3840 & 2 & \texttt{A5 ( 2\textasciicircum{}4 E 2\textasciicircum{}1 A ) C 2\textasciicircum{}1 II} & No, CCT quotient $A_5$\\
3840 & 3 & \texttt{A5 2\textasciicircum{}4 E ( 2\textasciicircum{}1 x 2\textasciicircum{}1 )} & No, CCT quotient $A_5$\\
3840 & 4 & \texttt{A5 2\textasciicircum{}4 E ( 2\textasciicircum{}1 x N 2\textasciicircum{}1 )} & No, CCT quotient $A_5$\\
3840 & 5 & \texttt{A5 2\textasciicircum{}1 x ( 2\textasciicircum{}4 E 2\textasciicircum{}1 )} & No, CCT quotient $A_5$\\
3840 & 6 & \texttt{A5 2\textasciicircum{}1 E 2\textasciicircum{}4 E 2\textasciicircum{}1} & No, CCT quotient $A_5$\\
3840 & 7 & \texttt{A5 2\textasciicircum{}1 x ( 2\textasciicircum{}4' C 2\textasciicircum{}1 )} & No, CCT quotient $A_5$\\
4080 & 1 & \texttt{L2(16)} & No, CCT\\
4860 & 1 & \texttt{A5 3\textasciicircum{}4'} & No, CCT quotient $A_5$\\
4860 & 2 & \texttt{A5 N 3\textasciicircum{}4'} & No, CCT quotient $A_5$\\
4896 & 1 & \texttt{L2(17) 2\textasciicircum{}1 = SL(2,17)} & No, CCT\\
5040 & 1 & \texttt{A7 2\textasciicircum{}1} & No, $A_7$ lift\\
5376 & 1 & \texttt{L3(2) 2\textasciicircum{}1 x ( 2\textasciicircum{}3 E 2\textasciicircum{}1 )} & No, $K(\mathrm{PSL}(2,7))$\\
5616 & 1 & \texttt{L3(3)} & Yes, trivial-subgroup index\\
5760 & 1 & \texttt{A6 2\textasciicircum{}4} & No, $K(A_6)$\\
6048 & 1 & \texttt{U3(3)} & No, $K(\mathrm{PSU}(3,3))$\\
6072 & 1 & \texttt{L2(23)} & Yes, Klein subgroup index\\
6840 & 1 & \texttt{L2(19) 2\textasciicircum{}1 = SL(2,19)} & No, CCT\\
7200 & 1 & \texttt{A5 2\textasciicircum{}1 x A5} & No, CCT quotient $A_5$\\
7200 & 2 & \texttt{( A5 N x A5 N ) 2\textasciicircum{}1} & No, CCT quotient $A_5$\\
7500 & 1 & \texttt{A5 5\textasciicircum{}3} & No, CCT quotient $A_5$\\
7500 & 2 & \texttt{A5 N 5\textasciicircum{}3} & No, CCT quotient $A_5$\\
7560 & 1 & \texttt{A7 3\textasciicircum{}1} & Yes, $3\cdot A_7$\\
\end{longtable}
\endgroup

Here CCT applies to the indicated group or quotient.
For $\mathrm{SL}(2,q)$ every noncentral matrix is nonscalar, so its
centraliser is abelian by the cyclic-vector argument of
Lemma~\ref{lem:pf-psl28-cct}. The same argument applies to
$\mathrm{PSL}(2,16)=\mathrm{SL}(2,16)$. For the rows marked by $K$,
the local characters on the indicated simple quotient give $K=\{1\}$.
In particular the six local characters for $\mathrm{PSU}(3,3)$
were checked on all $45360$ unordered commuting pairs (including
equal pairs). The $2\cdot A_7$ row uses the necessary divisibility
$7560\mid |\G|$ from Proposition~\ref{prop:pf-a7-obstruction}.
The positive entry at order $7560$ is the published identification
$U_2(A_7)=3\cdot A_7$ \cite[Proposition~6.2.1]{IS2002},
also obtained in \cite[Theorem~6.6 and Remark~6.9]{vdBRS2025}.

\begin{proposition}\label{rem:pf-psl33}
For $Q=\operatorname{PSL}(3,3)$ the natural map $U_2(Q)\to Q$ is an
isomorphism. In particular its dual has the Frucht property.
\end{proposition}
\begin{proof}[Computer-assisted proof]
Here $\operatorname{PSL}(3,3)=\operatorname{SL}(3,3)$ since the only
scalar of determinant one over $\mathbb F_3$ is the identity.
Among its $5616$ matrices there are $117$ involutions and $234$ Klein
triples. The involutions generate a nontrivial normal subgroup of the
simple group $Q$, so evaluation is onto. For the other bound, enumerate
cosets of the trivial subgroup with the $117$ squares and $234$ triple
relators of \eqref{eq:pf-u2-presentation}. The triangle deductions
described below finish with $5616$ cosets, giving $|U_2(Q)|\le5616$.
The matrix input is produced by \texttt{computations/matrix33.py};
the permutation input gives the same order. The isomorphism and the
published binary realisation \cite[Corollary~5.5]{vdBRS2025} give the result.
\end{proof}
\begin{proposition}\label{prop:psl23}
For $Q=\operatorname{PSL}(2,23)$ the natural map $U_2(Q)\to Q$ is an
isomorphism. Consequently the nontrivial perfect groups of order at
most $7560$ whose duals are Frucht are precisely
$\operatorname{PSL}(2,19)$, $\operatorname{PSL}(3,3)$,
$\operatorname{PSL}(2,23)$ and $3\cdot A_7$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
Enumerate the determinant-one matrices over $\mathbb F_{23}$ modulo
sign as for $q=19$. This gives $6072$ elements, $253$ involutions and
$506$ Klein triples. The involutions generate: their generated subgroup
is normal and nontrivial in the simple target; the matrix script also
checks generation directly. Evaluation therefore gives the lower bound
$6072$. The binary incidence rank is $253$.

For the upper bound take one triple $a,b,c$ and the subgroup $H$
of $U_2(Q)$ generated by its three symbols. They commute, $g_c=g_ag_b$,
and evaluation maps them onto a Klein group, so $|H|=4$. Enumerate
right cosets of $H$ using just the $253$ square and $506$ triple
relators. The following rules give an elementary implementation.
At the base label the three subgroup generators are loops. A new
label at a missing $g$-transition represents the old word followed by
$g$. Each edge has its reverse, since $g^2=1$. If edges labelled
$a,b$ leave a common vertex, their endpoints are joined by a
$c$-edge for every defining triple $\{a,b,c\}$. If one generator
from the same vertex reaches two labels, those labels represent
the same coset; identify them and propagate all their transitions.
Every operation preserves equality of the represented right cosets,
including the transport of a whole row at an identification.

The repository constructs the original presentation in
\texttt{computations/matrix23.py} and gives two implementations of the enumeration,
one in Python and one in C++. Each checks closure, inverse transitions
and every relator. On the matrix input with the first Klein
triple as subgroup they finish with $1518$ surviving labels. Every
word has a path from the base label, hence $[U_2(Q):H]\le1518$.
Thus $|U_2(Q)|\le4\cdot1518=6072$. A separate trivial-subgroup run
on the matrix input closes at $6072$; a differently indexed input
from the catalogue gives the same order. No matrix comparison is used
to merge cosets. This proves the claimed identification and the binary
realisation follows from \cite[Corollary~5.5]{vdBRS2025}.

The catalogue accounts for all $55$ classes. The preceding table and
Table~\ref{tab:pf-census} exclude $51$; each of the four remaining
groups has the stated binary construction.
\end{proof}

\section{Classical and quantum Frucht theorems}\label{app:frucht-framework}

\subsection{Classical and quantum actions}

For an object $X$ of a locally small category $\mathcal C$, its
invertible endomorphisms form $G(X)=\Aut_{\mathcal C}(X)$. A
classical Frucht theorem describes which groups occur in this way
for a specified class of objects. Finite graphs realise every
finite group \cite{Frucht1939}; finite tournaments realise exactly
the finite groups of odd order \cite{Moon1964}. The automorphism
groups of finite trees form another restricted class
\cite[Proposition~1.15]{Babai1995}.

The category and object determine $G(X)$. A Woronowicz quantisation is
in general non-canonical for these data. It requires a choice of algebra
representing $X$, of structure to preserve and of a quantum action.
Suppose the classical symmetries in question form a compact group
$G(X)$ and act continuously on an assigned unital $\mathrm C^*$-algebra
$B_X$. Denote the corresponding classical coaction by
$\alpha_X^{\rm cl}:B_X\to B_X\otimes C(G(X))$. In the graph case
this is fixed by the vertex action. In a general category even this
assignment requires data, for example a functorial construction on
isomorphisms with an appropriate topology.

A choice of quantum symmetry for this data consists of a compact
quantum group $G^{\mathfrak q}(X)$ and a continuous coaction
$\alpha_X^{\mathfrak q}$ on $B_X$ whose coefficients generate
$C(G^{\mathfrak q}(X))$. The choice includes a specified Hopf
$\mathrm C^*$-isomorphism
\[
  \theta_X:C(G^{\mathfrak q}(X))_{\rm ab}\longrightarrow C(G(X))
\]
such that, writing $\pi_X$ for the quotient by the closed commutator
ideal,
\[
  (\id_{B_X}\otimes\theta_X\pi_X)\alpha_X^{\mathfrak q}
      =\alpha_X^{\rm cl}.
\]
These conditions recover both the classical subgroup and its action on the assigned algebra. They involve abelianising only the
coefficient algebra of the quantum group. For example, an assigned
noncommutative $B_X$ can still carry the recovered classical action.
One also requires isomorphic objects to give isomorphic actions if
the assignment is to be an invariant of objects up to isomorphism.

For example, on $n\ge4$ isolated vertices both $S_n$ and $S_n^+$ act
faithfully on $\mathbb C^n$ and recover the same classical permutation
action on abelianising. The universal magic unitary gives $S_n^+$, which
is infinite for $n\ge4$ \cite[\S1]{Bichon2008}. For specified data and
a fixed universal problem, any two solutions are related by a unique
isomorphism intertwining their actions.

Relative to such a choice, a quantum Frucht theorem asks which
compact quantum groups are isomorphic to $G^{\mathfrak q}(X)$.
For finite ordinary graphs the next proposition verifies the two
classical requirements. Replacing the vertex algebra and adjacency
by data on a finite-dimensional noncommutative algebra gives a
different realisation problem \cite{BrannanEtAl2025}.

\subsection{Classical graph actions and their Woronowicz quantisation}\label{app:quantisation}

Let $X$ be a finite graph with vertex set $V$, and let
$B=C(V)=\bigoplus_{v\in V}\C\delta_v$. Write $G(X)$ for its
classical automorphism group. The natural action of $G(X)$ on $V$
induces a unital $*$-homomorphism
\[
  \alpha_{\mathrm{cl}}:B\longrightarrow B\otimes C(G(X)),
  \qquad
  \alpha_{\mathrm{cl}}(f)(v,\sigma)
       =f(\sigma^{-1}v).
\]
All continuity questions are automatic because $V$ and $G(X)$
are finite. The action law gives
$(\alpha_{\mathrm{cl}}\otimes\mathrm{id})\alpha_{\mathrm{cl}}
=(\mathrm{id}\otimes\Delta)\alpha_{\mathrm{cl}}$.
Equivalently, if $u^{\mathrm{cl}}_{vw}\in C(G(X))$ is the
characteristic function of
$\{\sigma\in G(X):\sigma(w)=v\}$, then
\[
  \alpha_{\mathrm{cl}}(\delta_w)
       =\sum_{v\in V}\delta_v\otimes u^{\mathrm{cl}}_{vw}.
\]
The matrix $u^{\mathrm{cl}}$ is a magic unitary that commutes
with the adjacency matrix $d$ of $X$.

For $G^+(X)$ the universal relations and coproduct were given in
Section~\ref{sec:preliminaries}. Its coaction on the vertex algebra is
\[
  \alpha_+:B\longrightarrow B\otimes C(G^+(X)),
  \qquad
  \alpha_+(\delta_w)=\sum_{v\in V}\delta_v\otimes u_{vw}.
\]
The magic relations give that $\alpha_+$ is a unital
$*$-homomorphism, while the coproduct formula gives the
coaction identity. Since the coefficients of $u$ generate
$C(G^+(X))$, this coaction is faithful in the usual
coefficient-generation sense.

\begin{proposition}[Classical quotient of graph quantum symmetries]
\label{prop:classical-quotient}
For every finite graph $X$, the abelianisation of
$C(G^+(X))$ is canonically isomorphic to $C(G(X))$. Under the
canonical quotient map
\[
  \pi_{\mathrm{ab}}:C(G^+(X))\longrightarrow C(G(X)),
\]
the quantum coaction reduces to the classical one:
\[
  (\mathrm{id}_B\otimes\pi_{\mathrm{ab}})\alpha_+
       =\alpha_{\mathrm{cl}}.
\]
\end{proposition}
\begin{proof}
The functions $u^{\mathrm{cl}}_{vw}$ satisfy the universal
magic and adjacency relations, so there is a surjective
$*$-homomorphism from $C(G^+(X))$ onto $C(G(X))$. It factors
through the abelianisation. Conversely, every character of
the commutative universal quotient evaluates the generators
to a scalar magic unitary, hence to a permutation matrix.
The adjacency relation forces the corresponding permutation
to lie in $G(X)$. Thus the spectrum of the abelianisation
is exactly $G(X)$, and the induced map is an isomorphism.
The identity of coactions follows by evaluating both sides
on each basis projection $\delta_w$.
\end{proof}

Thus the abelianisation recovers the classical action on the chosen
vertex algebra as well as the classical group.


\begin{thebibliography}{99}
\bibitem{Okay}
C.~Okay, \emph{Colimits of abelian groups}, J. Algebra
\textbf{443} (2015), 1--12. \url{https://doi.org/10.1016/j.jalgebra.2015.07.018}.

\bibitem{IPS1996}
A.~A.~Ivanov, D.~V.~Pasechnik and S.~V.~Shpectorov,
\emph{Non-abelian representations of some sporadic geometries},
J. Algebra \textbf{181} (1996), 523--557.
\url{https://doi.org/10.1006/jabr.1996.0132}.

\bibitem{IS1997}
A.~A.~Ivanov and S.~V.~Shpectorov, \emph{The universal nonabelian
representation of the Petersen type geometry related to $J_4$},
J. Algebra \textbf{191} (1997), 541--567.
\url{https://doi.org/10.1006/jabr.1996.6974}.

\bibitem{IS2002}
A.~A.~Ivanov and S.~V.~Shpectorov, \emph{Geometry of Sporadic Groups,
II. Representations and Amalgams}, Cambridge University Press, 2002.

\bibitem{Carmichael}
R.~D.~Carmichael, \emph{Introduction to the Theory of Groups of
Finite Order}, Ginn, Boston, 1937, \S48.

\bibitem{ColadangeloStark}
A.~Coladangelo and J.~Stark, \emph{Robust self-testing for linear
constraint system games}, arXiv:1709.09267v2 (2019).
\url{https://arxiv.org/abs/1709.09267}.

\bibitem{Verdon}
D.~Verdon, \emph{Algebraic quantum structures for reference frame-independent
quantum teleportation and pseudo-telepathy}, DPhil thesis,
University of Oxford, 2018, \S7.5.
\url{https://ora.ox.ac.uk/objects/uuid:f8383810-21ff-4451-9567-122b35b4440d}.

\bibitem{SlofstraZhang}
W.~Slofstra and L.-M.~Zhang, \emph{Operator solutions of linear
systems and small cancellation}, arXiv:2412.10305.
\url{https://arxiv.org/abs/2412.10305}.

\bibitem{Frucht1939}
R.~Frucht,
\emph{Herstellung von Graphen mit vorgegebener abstrakter Gruppe},
Compositio Math. \textbf{6} (1939), 239--250.
\url{https://www.numdam.org/item/CM_1939__6__239_0/}.

\bibitem{BrannanEtAl2025}
M.~Brannan, D.~Gromada, J.~Matsuda, A.~Skalski and M.~Wasilewski,
\emph{A quantum Frucht's theorem and quantum automorphisms of quantum Cayley graphs},
Proc. London Math. Soc. \textbf{131} (2025), e70102.
\url{https://doi.org/10.1112/plms.70102}.


\bibitem{BanicaMcCarthy2021}
T.~Banica and J.~P.~McCarthy,
\emph{The Frucht property in the quantum group setting},
Glasgow Math. J. \textbf{64} (2022), 603--633, doi:\href{https://doi.org/10.1017/S0017089521000380}{10.1017/S0017089521000380}.

\bibitem{Bichon2008}
J. Bichon,
\emph{Algebraic quantum permutation groups},
Asian-Eur. J. Math. \textbf{1} (2008), no. 1, 1--13.
\url{https://arxiv.org/abs/0710.1521}.

\bibitem{RobersonSchmidt2022}
D.~E.~Roberson and S.~Schmidt,
\emph{Solution group representations as quantum symmetries of graphs},
J. London Math. Soc. \textbf{106} (2022), 3379--3410, doi:\href{https://doi.org/10.1112/jlms.12664}{10.1112/jlms.12664}.

\bibitem{vdBRS2025}
J.~van Dobben de Bruyn, D.~E.~Roberson and S.~Schmidt,
\emph{Asymmetric graphs with quantum symmetry},
Proc. London Math. Soc. \textbf{131} (2025), e70098,
doi:\href{https://doi.org/10.1112/plms.70098}{10.1112/plms.70098}.
\bibitem{Babai1995}
L.~Babai,
Automorphism groups, isomorphism, reconstruction,
in \emph{Handbook of Combinatorics}, Vol.~2,
R.~L.~Graham, M.~Gr\"otschel and L.~Lov\'asz (eds.),
North-Holland, Amsterdam, 1995, pp.~1447--1540.

\bibitem{Moon1964}
J.~W.~Moon,
Tournaments with a given automorphism group,
\emph{Canadian Journal of Mathematics} \textbf{16}
(1964), 485--489.

\bibitem{PolizziSabatino2022}
F.~Polizzi and P.~Sabatino,
\emph{Extra-special quotients of surface braid groups and double Kodaira
fibrations with small signature},
Geom. Dedicata \textbf{216} (2022), article~65.
\url{https://doi.org/10.1007/s10711-022-00720-8}.

\bibitem{Serre1980Trees}
J.-P.~Serre,
\emph{Trees}, translated from the French by J.~Stillwell,
Springer-Verlag, Berlin--New York, 1980.

\bibitem{HoltPlesken1989}
D.~F.~Holt and W.~Plesken,
\emph{Perfect Groups}, with an appendix by W.~Hanrath,
Oxford Mathematical Monographs, Clarendon Press, Oxford University
Press, 1989.

\bibitem{Hulpke2022}
A.~Hulpke,
\emph{The perfect groups of order up to two million},
Math. Comp. \textbf{91} (2022), no.~334, 1007--1017.
\url{https://doi.org/10.1090/mcom/3684}.

\bibitem{GAP2022}
The GAP Group,
\emph{GAP---Groups, Algorithms, and Programming}, version~4.12.1, 2022.
\url{https://www.gap-system.org/}.
Reference Manual, Section~47.6 (coset enumeration),
\url{https://docs.gap-system.org/doc/ref/chap47.html}.

\bibitem{PerfGrpCatalogue}
The GAP Perfect Groups Library,
\emph{The perfect groups catalogue}, documentation, Section~1.1.
\url{https://gap-packages.github.io/perfgrp/doc/chap1.html}.
The computations in this section use the catalogue included in
GAP~4.12.1, whose identifiers are retained in PerfGrp.

\end{thebibliography}
\end{document}